\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting inversions by packed Walsh transforms},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[1]
\newcommand{\lean}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\Wal}{\mathcal W}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dotp}[2]{\langle #1,#2\rangle}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\third}{\floor{\sqrt{\floor{\log H}}}+1}
\newcommand{\loss}{2^{O((\log\log H)^2)}}
\title{Counting inversions by packed Walsh transforms}
\author{}
\date{\vspace{-1.5em}December 2026}
\begin{document}
\maketitle
\begin{abstract}
We count inversions of $n$ word keys, allowing ties, deterministically in
worst-case time
\[
   \frac{n\sqrt{\log n}}{(\log\log n)^{1/4}}\,
   2^{O((\log\log\log\log n)^2)}
\]
and linear space on a uniform word RAM, making the subpower factor
in Yin's bound explicit. Short residues and rotating counters also
give the number of inversions ending at each index in the same time.
This improves offline planar orthogonal range counting with individual
answers. Our packed stable partition uses two block transpositions
and a length-$2^h$ Walsh circuit over a prime field with
$2^h\sqrt h\,2^{O((\log\log h)^2)}$ binary linear gates. Lean proofs
give explicit time bounds including circuit search and all table
construction, even with just addition, subtraction, comparison,
shifts and memory.
\end{abstract}

\section{Introduction}
For a list $A$ of length $n$ write
\[
  \Inv(A)=\abs{\{(i,j):0\le i<j<n,\ A[i]>A[j]\}}.
\]
Use base-two logarithms and $[m]=\{0,\ldots,m-1\}$.
Set $\bits(x)=1+\floor{\log x}$ for $x>0$ and $\bits(0)=1$.
Let $K=\bits(n)$, $N=2^K$, $H=\bits(K)$, $J=\third$,
$J_*=\bits(\bits(H)-1)$ and $\Lambda=\min\{512J,2^{21}J_*^2\}$.

\begin{theorem}\label{thm:main}
There is a fixed deterministic word RAM program counting inversions of
a permutation of $[n]$. Another such program handles arbitrary unsigned
$16(K+1)$-bit keys. In both cases the word size is $w=16(K+1)$.
The answer is one exact word. The peak memory is at most $32$ banks of
$16N$ words and a constant number of registers. For every input,
including the empty list, the time $T$ with all preprocessing satisfies
\begin{equation}\label{eq:quartic}
   T^4 H\ \le\ (n+1)^4 K^2\,2^\Lambda.
\end{equation}
On words of $8w$ bits, with the same allowed inputs and three times the
bank capacity, a fixed program using no division or remainder achieves
\eqref{eq:quartic} up to a constant multiplier on the right. With
four times the original bank capacity this also holds without
multiplication.
\end{theorem}

\begin{theorem}\label{thm:vector}
A fixed program on the same unsigned keys computes $\Inv(A)$ and every
\[
  I_i=\abs{\{j:0\le j<i,\ A[j]>A[i]\}}\qquad (i\in[n])
\]
in one run with the same word size, space and bound~\eqref{eq:quartic}.
The last variant of Theorem~\ref{thm:main}, using neither multiplication
nor division or remainder, also applies.
\end{theorem}

\noindent
The time is $n\sqrt K\,H^{-1/4}\loss$ as $n$ grows.
For each fixed $\eta>0$ this is
$o(n\sqrt K\,H^{-1/4+\eta})$, since $(\log\log H)^2=o(\log H)$.
The program is independent of $\eta$. The constants in
\eqref{eq:quartic} are intentionally large. This is an asymptotic result.

\paragraph{Machine.}
A register initially holds $n$. Bank zero contains the keys in order
at positions $0,\ldots,n-1$. All other cells and registers start at
zero. Bank one, cell zero, receives the total. In
Theorem~\ref{thm:vector}, bank nine receives $I$ in order.
Reads and writes have
one literal bank and a computed cell index. Operations on unsigned
words are comparison, shifts by fewer than the word size, addition
and subtraction truncated at zero. The basic machine also has
multiplication, quotient and remainder with positive divisor. We
state explicitly where instructions are removed.
Truncated subtraction can use comparison and a branch. Every literal
and every intermediate value evaluated must fit in one word, including
products before shifts. Each expression node, including an operand or
read, costs one. Stores, scoped bindings, branches and sequencing each
charge one in addition to their evaluated parts. A skip costs one.
A counted loop evaluates its bound once, charges two plus two per
iteration, and charges all iterations of its body. Code is finite
and nonrecursive, with fixed register names. The bound $N\le 2(n+1)$
and $32\cdot16N\le 2^w$ allow a single address space, for instance by
interleaving the banks. The same holds with the enlarged parameters.
Charging an initial clearing pass would add $O(n+1)$ time.

\begin{table}[t]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Method & Answers & Worst-case time, $n\to\infty$\\
\midrule
Chan and P\u{a}tra\c{s}cu \cite{cp}
 & Total, individual & $O(n\sqrt K)$\\
Yin \cite{yin}, fixed $\eta>0$
 & Total & $O_\eta(n\sqrt K\,H^{-1/4+\eta})$\\
\textbf{Theorems~\ref{thm:main} and~\ref{thm:vector}}
 & Total, individual & $n\sqrt K\,H^{-1/4}\loss$\\
\bottomrule
\end{tabular}
\caption{Deterministic word RAM upper bounds with $\Theta(\log n)$-bit
words. Stable ranking takes linear time. No program needs an exponent
loss parameter as input.}\label{tab:prior}
\end{table}

\paragraph{Comparison.}
Chan and P\u{a}tra\c{s}cu \cite{cp} group rank bits into short records
and process one bit at a time inside a group. Yin \cite{yin} processes
a larger digit by routing one batch through two block transpositions.
Yin obtains the cost of transposition via a tape simulation using
Harvey and van der Hoeven \cite[Corollary 6.2]{hvh} and
OpenAI \cite[Theorem 1.1]{tape}. Table~\ref{tab:prior} compares
the stated guarantees. The last two rows have the same limiting
exponents. We bound the remaining factor by an explicit function,
giving a little-$o$ improvement over every fixed-loss envelope in the
second row. A collection of fixed-loss
bounds with unspecified constants alone does not imply this rate.
We make no lower-bound claim on the running time of any prior algorithm.

For individual answers, Chan and P\u{a}tra\c{s}cu
\cite[Theorem 2.2 and Corollary 2.3]{cp} give the first row for
offline planar dominance and rectangle counts. They store short
answers in small subproblems and reverse stable splits to recover
the order. Yin \cite[Section 6]{yin} gives one total for bichromatic
dominance. Our method carries only residues through stable partitions.
A scan in original order recovers the exact answers even if one
residue has wrapped many times. This yields the last row for all
these problems (Section~\ref{sec:vector}).

\paragraph{Approach.}
We retain the grouping and batching framework. For a batch of $2^h$
words, a circuit for a Walsh transform of length $2^h$ can apply
different exclusive-or shifts to many columns at once. The circuit
acts on small field elements, so a table can evaluate one gate on all
the packed columns of two words. Two local permutations and one such
shift transpose a square array of blocks. Splitting records into pieces
makes the routing between the two transpositions particularly simple.
Both ideas have precedents in the routing constructions of
Zhou \cite{zhou}. The new quantitative step is to control the
dependence on $h$ of the circuit size while keeping the field small
enough for packing. Sections~\ref{sec:walsh}--\ref{sec:scale}
specialize the prediction and correction method of OpenAI
\cite[Sections 4 and 5]{fourier}. Sections~\ref{sec:commutator}
and~\ref{sec:strong} sharpen the bound. The main idea is to
implement a weighted sum of transforms using smaller weighted sums.
Two shared commutators can select a different letter of the
alphabet in each label block. Applying this selection twice replaces
a pair of costly changes of basis. We keep two forms
of the data so a costly conversion can be shared across many steps.
The RAM finds a short circuit by bounded deterministic search.
No tape simulation or circuit description is assumed by the RAM.

\section{Counting with packed digits}\label{sec:count}
We first describe the use of the transform. A \emph{strip} consists
of consecutive bits of a padded rank. Its record is just that part of
the rank, stored with enough leading zeros for a fixed record width.
Within a strip we process several bits, called a \emph{digit}, at a
time. The main constraint is that all digits of a batch fit together
in one word, even though their records span many words.

\subsection{Ranks and strips}
For general keys, start with the list of indices in increasing order.
Use $16$ stable counting-sort passes, from low to high, with digits of
$K+1$ bits. At each pass, count frequencies in $2N$ buckets, sum them
to get the starts, then scan the indices in their current order,
writing each at its bucket cursor and incrementing the cursor. Copy
back. By induction, indices are ordered by the low bits processed so
far with ties in original order. Write the position of each index back
to that index in the input bank after the last pass. For $i<j$, the
rank at $i$ exceeds the rank at $j$ exactly when $A[i]>A[j]$. All
pointers and counts are at most $2N$, and every digit starts below
bit $w$. This takes $O(N)$ steps and cells. Skip this conversion for
a permutation.

Append $n,n+1,\ldots,N-1$ to the ranks in this order. The program
generates those entries by using the position itself when it is at
least $n$. The padded input is a permutation of $[N]$ with the same
inversions. Use the following identity for any ordered list $X$ of
nonnegative integers and positive $b$. With $X_j$ the subsequence
with quotient $j$ on division by $b$,
\begin{equation}\label{eq:split}
 \Inv(X)=\Inv\big((\floor{x/b})_{x\in X}\big)
        +\sum_j\Inv\big((x\bmod b)_{x\in X_j}\big).
\end{equation}
Different quotients decide a pair immediately. For equal quotients
the remainders decide it and the pair order in $X_j$ is unchanged.

Choose the greatest integer $h\ge0$ with $h2^{8h}\le K^2$. Here we
describe the branch $h\ge64$. Section~\ref{sec:small} treats the
remaining inputs. Set
\begin{align}
  s=2^h,\qquad B=s^2,\qquad M=s^3,\qquad
  \ell&=\floor{K/(2^{17}Mh)}, \label{eq:params}\\
  a=h\ell,\qquad L=sa,\qquad W&=BL=Ma. \nonumber
\end{align}
Since $2^{17}h\le 2^h$ for $h\ge64$ and $2^{4h}\le K$, we have
$\ell\ge1$ and
\begin{equation}\label{eq:room}
     2^{17}W\le K\le 2^{18}W,\qquad Mh\le W.
\end{equation}
A logical word holds $B$ records of $L$ bits. A batch is $s$ such
words or $M$ records.

First handle the bottom $3h$ bits. Group by the higher bits with a
stable scan, packing the low $3h$ bits of the $M$ ranks in each group
into one word of at most $3W$ bits. A table counts their internal
inversions directly. Now partition the higher bits into strips of
width $L$ from the bottom up, shortening the top strip as needed.
For a strip of width $d$ with $l$ bits below it, scan the original
padded ranks and append
\[
   \floor{x/2^l}\bmod 2^d
   \quad\text{to group}\quad \floor{x/2^{l+d}} .
\]
Thus each group has $2^{l+d}$ entries in position order. Compute
the strip inversion count in each group and add to the answer.
Indeed, each inverted pair is counted in precisely the strip
containing its most significant differing bit, or at the bottom.
This is also the iterated identity~\eqref{eq:split}. Each scan uses
$O(N)$ time.

\subsection{Inside a strip}
When $e$ bits remain unresolved, every parent contains $2^{l+e}$
records, the low $e$ bits of the strip for each rank with a common
prefix, in original order. Set
\[
  e'=\max(0,e-h),\qquad k=2^{e-e'},\qquad b=2^{e'}.
\]
The tag of record $x$ is $\floor{x/b}<k\le s$. Count tag inversions
and stably distribute $x\bmod b$ to the child of that tag, still in
an $L$-bit field. Each child has exactly $2^l b$ records, since the
ranks form a permutation. This proves the invariant for the next
level. Even the last children have sizes divisible by $M=2^{3h}$.
All input batches are full. Iterating from $e=d$ to zero implements
\eqref{eq:split} within the strip.

Copy the packed parent to scratch space before overwriting it. Scan
in batches. A table extracts $B$ consecutive tags in $h$-bit fields
from each word given $b$. Concatenate by shifts and additions into
a single string of $Mh$ bits. This string determines the internal
inversion count and, for each $j<k$, the batch frequency $f_j$ and
the starting offset $\sum_{i<j}f_i$ in a stable partition. Tabulate
these functions. For the $P$ records already scanned in the parent,
keep child lengths $c_j$. In addition to the internal count, charge
\begin{equation}\label{eq:cross}
   \sum_{j<k} f_j\left(P-\sum_{i\le j}c_i\right).
\end{equation}
For each new occurrence of $j$ the factor in parentheses counts
exactly the earlier tags strictly above $j$. A running sum of the
\emph{old} lengths gives all products in $O(k)$ steps, updating
each length to $c_j+f_j$ after use. For every partial scan, the
increments are disjoint counts of pairs. All lengths and running
sums are at most $N$, every product is at most $N^2$, and the
accumulator is at most $N^2<2^w$.

\paragraph{Worked example.}
Use a small illustration with $h=1$, $s=2$, $B=4$, $M=8$,
$L=2$ and five rank bits, ignoring the asymptotic choice of $h$.
Take two copies in succession of the following two batches of
two-bit records, written in decimal.
\[
\begin{array}{@{}lcc@{}}
\toprule
   &\text{first batch}&\text{second batch}\\
\midrule
 x          &2\,1\,3\,2\ \ 0\,1\,3\,0&0\,2\,3\,0\ \ 1\,2\,1\,3\\
 \floor{x/2}&1\,0\,1\,1\ \ 0\,0\,1\,0&0\,1\,1\,0\ \ 0\,1\,0\,1\\
 \text{low bit in tag order}&1\,0\,1\,0\mid0\,1\,0\,1&
                                  0\,0\,1\,1\mid0\,1\,0\,1\\
\bottomrule
\end{array}
\]
To obtain a permutation of $[32]$, replace the successive occurrences
of each $x$ by $8x,8x+1,\ldots,8x+7$. The bottom contributes zero.
The first two tag strings have $11$ and $7$ internal inversions.
The four earlier ones and four later zeros add $16$, making $34$.
The repeated half contributes another $34$ and the two halves give
$8\cdot8$ cross pairs, for $132$ tag inversions. Concatenating the
left and right parts of the last row in their respective children,
with the repetition, gives $30$ and $28$ further inversions. The
answer is $190$.

\subsection{Moving a batch and appending fragments}\label{sec:move}
Regard an $L$-bit record as $s$ pieces of $a$ bits each. A local
lookup on each row reduces each of its $B$ records modulo $b$ and
groups the pieces by piece number. This gives an $s$-by-$s$ array
with blocks of $Ba$ bits, with row $i$ and column $j$ containing
piece $j$ of all records in row $i$. Transpose the blocks. Now
one row holds the same piece of all $M$ records in order. Using
the tag string and the row, a lookup places the pieces in stable
tag order. This is a single function of at most $2W$ bits. Apply
it to every row. Transpose again and undo the local grouping.
For each record the pieces all made the same move, so this is
the desired stable list of remainders. In particular there is no
routing problem left for the table generator to solve. Figure~\ref{fig:batch}
tracks the pieces in the first batch of the example.

\begin{figure}[ht]
\centering
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Operation just completed & Row 0 & Row 1\\
\midrule
Split locally & $0123_x\mid0123_y$ & $4567_x\mid4567_y$\\
Transpose & $0123_x\mid4567_x$ & $0123_y\mid4567_y$\\
Stable lookup & $1457_x\mid0236_x$ & $1457_y\mid0236_y$\\
Transpose & $1457_x\mid1457_y$ & $0236_x\mid0236_y$\\
\bottomrule
\end{tabular}
\caption{A batch of eight records, with positions numbered from zero.
Here $1457_x$ means the four $x$ pieces of records $1,4,5,7$, in that
order. The tag string is $10110010$ and the two pieces $x,y$ are
labeled even when their values coincide. The middle lookup can see
all eight positions in one word. After the last line a local
interleaving recovers the records.}\label{fig:batch}
\end{figure}

Here are details of the storage convention. Use low-order fields
first. A stream of capacity $c$ starting at rank offset $r$ is
allocated cells starting at $4r$ in the stream bank. Its contents at
length $u$ are the base-$2^W$ digits of the concatenated bit string,
through cell $\floor{u/B}$ inclusive. This includes a zero digit
when $B\mid u$. Clear just the length and first cell to initialize.
If an interval of $f_j$ records starts at batch position $v$, use
$\floor{f_j/B}+1$ windows at offsets $t=0,B,\ldots,\floor{f_j/B}B$,
with lengths $m=\min(B,f_j-t)$. In the final window $m$ may be zero.
For $i=v+t$, $d_0=\floor{i/B}$, extract
\[
 z=\floor{(Y_{d_0}+2^W Y_{d_0+1})/2^{L(i\bmod B)}}
        \bmod 2^{Lm},
 \qquad Y_s=Y_{s+1}=0,
\]
where $Y$ is the reordered batch. The two zeros are written explicitly.
For a stream at length $u$, add $z2^{L(u\bmod B)}$ to its current
last digit and store the low $W$ bits and the quotient by $2^W$ in
that cell and its successor. The occupied and new bits are disjoint.
The read and the sum use at most $2W$ bits, and the invariant on
the last digit follows even when $m=0$. For a single-record append
in a regrouping scan the same rule applies, using the relevant field
width and packet size. At the bottom these are $3h$ and $M$.

The last possible stream write is at most $4r+c+1<4(r+c)$ since
$c\ge1$. Children subdivide the allocated interval of their parent.
The scratch copy prevents overwriting unread data. Other parents
are untouched. The total number of windows per batch is at most
$M/B+k\le 2s$. Parent copies cost $s$ words per batch and clearing
lengths and first cells costs at most $s$ per parent. Thus, apart
from two transpositions, the work is $O(s)$ per batch, including
unpacking and all the counts in~\eqref{eq:cross}.

\section{Packed transposition}\label{sec:transpose}
For $h\ge1$, identify $[s]$ with $\F_2^h$ by the binary expansion.
Over a field of odd characteristic let
\[
  \Wal_h[y,x]=(-1)^{\dotp yx},\qquad x,y\in\F_2^h .
\]
Here and below a binary pairing in an exponent takes values $0,1$.
For $z\ne0$ the sum $\sum_x(-1)^{\dotp xz}$ vanishes by pairing
the two choices in any position set in $z$. Consequently
$\Wal_h^2=s\Id$ and
\begin{equation}\label{eq:shift}
   s^{-1}\Wal_h\diag\big((-1)^{\dotp yc}\big)_{y}\Wal_h
   \quad\text{takes }(v_x)_x\text{ to }(v_{x+c})_x .
\end{equation}

\begin{lemma}\label{lem:transpose}
Suppose $s<p\le2s$ is prime and $\Wal_h$ over $\F_p$ has a binary
linear circuit of $g\le 3sh$ gates with direct wire outputs. With
the tables of Section~\ref{sec:tables}, a block transposition costs
$O(s+g)$ RAM steps, using $O(s+g)$ working words.
\end{lemma}

\begin{proof}
Use the following path for a block initially in row $i$, column $j$.
Addition in the subscripts is binary exclusive-or.
\[
   (i,j)\longmapsto(i,i+j)
         \longmapsto(j,i+j)\longmapsto(j,i).
\]
The first and last moves are row lookups. Between them each column
$c$ needs the shift by $c$ in~\eqref{eq:shift}. Divide each block
into $B\ell$ fields of $h$ bits. A row holds $M\ell$ such fields.
Regard them as distinct lanes of a parallel calculation, each lane
running down the rows. All the initial values are below $p$. A lookup
spreads a row into lanes of $2h$ bits, enough to store any canonical
residue, using $2W$ bits total.

Store one packed word for each wire, with a zero wire and $s$ input
wires first. A gate $x,y\mapsto\alpha x+\beta y$ reads two indicated
words and looks up the word obtained by reducing the linear
combination separately in every lane. Copy out the $s$ selected
words. Next a table indexed by the frequency row $y$ and its word
multiplies every lane in column $c$ by $s^{-1}(-1)^{\dotp yc}$.
Run the same circuit again. By~\eqref{eq:shift} every result is
the residue of an original $h$-bit field and is therefore that exact
integer. A lookup shrinks the lanes. No word multiplication is used
to simulate a simultaneous field product. The lookups isolate carries
and the lane width never grows with the circuit depth. The two row
permutations and all copying and conversions cost $O(s)$, and each
gate costs $O(1)$ including its description accesses.
\end{proof}

The elementary circuit for $\Wal_h$ mixes pairs along one bit at a
time in $O(sh)$ gates. To obtain the time in
Theorem~\ref{thm:main} we need a quantitative improvement for a
single transform. In particular we will pay for the cost of
changing bases in a recursive circuit. The next five sections
concern scalar circuits only.

\section{A first quantitative Walsh circuit}\label{sec:walsh}
A binary gate takes two already available scalars, either of which
may be zero, and forms a fixed linear combination over the field.
Inputs and gates may be used any number of times. Outputs select wires.
In particular we charge for output scaling. A square transform on
$X$ has \emph{rate} at most $c$ if there is a circuit using at most
$c|X|$ gates. Relabeling indices costs no gates. Rates add for
composition and for tensor products, by applying each factor on its
own fibers. A dense map from $a$ to $b$ scalars costs at most
$(a+1)b$ gates by accumulation. A binary butterfly on each bit thus
gives rate at most $3h$ for $\Wal_h$.

\begin{theorem}\label{thm:walsh}
Let $F$ be a finite field in which $0,\ldots,h$ have distinct images.
For any $z\ge0$ with $h\le 2^{2z}$, the rate of $\Wal_h$ is at most
\[
   C(z)=2^{z+8(\floor{\sqrt{256z}}+1)} .
\]
Consequently for $h\ge1$ the size is at most
$2^h\sqrt h\,2^{O(\sqrt{\log(h+1)})}$.
\end{theorem}

OpenAI \cite[Theorem 1.1]{fourier} proves a rate lower bound of order
$\sqrt h$ and upper bounds $O_\varepsilon(h^{1/2+\varepsilon})$ for
every fixed $\varepsilon>0$, in particular for Walsh over arbitrary
odd-characteristic fields. The upper bound here uses a restriction
on the characteristic to interpolate in one variable. We give
details because the quantitative loss matters even when the number
of axes grows inside the recursion. The scalar linear lower bound
does not apply to the RAM computation of inversions.

\subsection{The shared axes}
A recursive step will have $m$ main axes and $P$ auxiliary axes, each
of $2i$ bits, with $m$ odd. Extra bits supply independent copies
labeled by a pair in $[r]\times V$. We call the first coordinate a
row and the second a label. These indices are unrelated to the rows
of the RAM transposition. We will perform the same transform on
all copies, then transform their indexing bits separately.

On one axis use $A=2^{-i}\Wal_{2i}$ in odd characteristic, so
$A^2=\Id$. For each main axis $j$, let $Q_j$ apply $A$ there and
on \emph{all} auxiliaries, leaving every other main axis unchanged.
The $Q_j$ commute and their product $Z$ applies $A$ on every axis,
since each auxiliary is transformed an odd number of times.
A single final scaling removes all normalizations.
We need two different operations.
\begin{enumerate}
\item In a common eigenbasis for the $Q_j$, we can see which
      predictions of $Z$ need correction. We change basis on a small
      number of linear combinations of the rows.
\item On the original data, we need to apply a weighted sum
      $\sum_j\lambda_j Q_j$ to all labels. Its weights can vary by
      row. Section~\ref{sec:route} shares work across the $m$ terms
      using the label coordinate.
\end{enumerate}
This order of operations avoids applying $m$ large transforms on
every copy.

\begin{lemma}\label{lem:axis}
If $\Wal_i$ has rate at most $c$, the two changes of basis for $A$
can be made at rate at most $c+2$ each. The eigenvalues are signs.
\end{lemma}
\begin{proof}
Use coordinates $(u,v)$ for the ordinary bit vector $(u+v,v)$.
The binary pairing becomes $u\cdot u'+u\cdot v'+v\cdot u'$.
Let $E_0$ apply $\Wal_i$ on $v$ only. Summing the character of
$v\cdot(y+u')$ over $v$ shows that
\[
   (E_0 A x)(u,y)=(-1)^{u\cdot y}(E_0 x)(y,u).
\]
Indeed the sum is $2^i$ at $u'=y$ and zero otherwise, absorbing
the normalization. In these coordinates the signed swap has
one-element orbits on the diagonal and two-element orbits elsewhere.
Leave the first kind alone. On each pair take the sum and difference,
which have opposite eigenvalues, with the common swap sign included.
The inverse uses half-sums and half-differences. Each direction costs
at most one gate per scalar beyond $E_0$ or $E_0^{-1}$, and the
latter includes one scaling.
\end{proof}

Apply this basis independently on all axes. Write $E$ for the resulting
map, including the identity on $V$. Both $E$ and $E^{-1}$ have rate
at most $e=(m+P)(c+2)$. A spectral coordinate has a sign vector
$y\in\F_2^m$, so that $Q_j$ acts by $(-1)^{y_j}$ and $Z$ by
$\zeta=(-1)^{\wt(y)}$, where $\wt$ denotes Hamming weight.

\subsection{Prediction}
Fix positive integers $k,d,r$ with $k^2\ge2m$ and $2^d\ge16r$.
Put $g=kd$ within this section. Assume that the field contains
distinct images of $0,\ldots,r$, with $r\ge m^2$.

\begin{lemma}\label{lem:mask}
There are masks $\sigma_1,\ldots,\sigma_r\in\F_2^m$ such that for
each $y\in\F_2^m$ at most $m$ rows fail
\begin{equation}\label{eq:near}
    |2\wt(y+\sigma_j)-m|<g .
\end{equation}
\end{lemma}
\begin{proof}
For a uniform mask let $a=\wt(y+\sigma)$ and $b=m-a$. Consider the
two weights $(k+1)^a(k-1)^b$ and $(k-1)^a(k+1)^b$. Each has mean
$k^m$ by the binomial theorem. If $a-b\ge kd$, the first is at least
$2^{d-1}k^m$, since $(1+1/k)^k\ge2$ and
$(1-1/k^2)^b\ge1-b/k^2\ge1/2$. Interchange the two weights for
$b-a\ge kd$. Thus failure has probability at most $4/2^d\le1/(4r)$.
With $r$ independent choices the probability that some $y$ fails on
$m$ specified distinct rows for some ordered choice of the rows is
at most $2^m r^m(4r)^{-m}<1$. This proves the existence claim.
\end{proof}

For row $j$ form the operator
$S_j=\sum_{\nu=1}^m (-1)^{(\sigma_j)_\nu}Q_\nu$.
Its eigenvalue is $m-2a$ for $a=\wt(y+\sigma_j)$. Interpolate a
polynomial $f$ such that $f(m-2a)=(-1)^a$ whenever $0\le a\le m$
and $|2a-m|<g$. The nodes are distinct since $2$ is invertible and
the integers $0,\ldots,m$ are distinct in the field. Lagrange
interpolation works and at most $2g+1$ nodes are needed. If there
are no nodes use zero. Evaluate $(-1)^{\wt(\sigma_j)} f(S_j)$ by
Horner's rule on the input row. Each step uses one weighted sum of
the $Q_\nu$ and a scalar combination with the original row.

Denote the resulting operator on all rows by $D$. At each spectral
coordinate it is diagonal on the rows with entries $\alpha_j$.
Since $\wt(y+\sigma_j)$ and $\wt(y)+\wt(\sigma_j)$ have the same
parity, $\alpha_j=\zeta$ except possibly on a prescribed set $S$ of
at most $m$ rows. The set can depend on the spectral coordinate, but
is independent of the input values. The masks and interpolation
coefficients are fixed in a circuit existence proof. No probability
of failure is incurred when running the algorithm.

\subsection{Exact correction}\label{sec:repair}
Let $R$ be the $m$-by-$r$ matrix with entries
$R_{ij}=\theta_j^i$, $0\le i<m$, for distinct field elements
$\theta_j$. Every set of at most $m$ columns has a left inverse by
the Vandermonde determinant. For each spectral coordinate choose
$U$ of shape $r$ by $m$ such that $UR$ is the identity on vectors
supported on $S$, with zero rows outside $S$. This is obtained by
inverting the first $|S|$ rows restricted to those columns and
padding by zeros, including the empty case.

Take the $m$ row combinations $R X$ and $R D X$ \emph{before}
spectral conversion. These combinations commute with the common
basis change $E$. Thus after two conversions of $m$ rows we have,
at the given coordinate with spectral input $x$,
\[
   q=R\big((\alpha_j-\zeta)x_j\big)_j .
\]
Define $\gamma_j=-(\alpha_j+2\zeta)/2$ and compute the $m$-vector
\[
   y= U^{\mathsf T}\diag(\gamma_j) Uq .
\]
All matrices here are fixed for the coordinate, so one dense
$m$-by-$m$ map suffices. For $Y=R^{\mathsf T}y$ we have
$Y_j=\gamma_j(\alpha_j-\zeta)x_j$ on $S$, by the left inverse
property and its transpose. We need no condition on $Y_j$ outside
$S$. Convert the compressed arrays $y$ and $\zeta y$ back by
$E^{-1}$, then expand with $R^{\mathsf T}$. Denote the resulting
physical arrays by $\widehat Y$ and $\widehat Y'$.

The corrected output is
\begin{equation}\label{eq:cubic}
  (3D-D^3)X/2 + \widehat Y' - D\widehat Y .
\end{equation}
Indeed, for $\zeta^2=1$,
\[
  (3\alpha-\alpha^3)/2-\zeta
       = -(\alpha+2\zeta)(\alpha-\zeta)^2/2 .
\]
On $S$, the term $(\zeta-\alpha_j)Y_j$ cancels this error times
$x_j$. Off $S$, both terms of the error are zero. This proves
exactness. The double zero of the cubic error permits a lift whose
uncontrolled entries disappear automatically.

For instance, if only one row can be wrong at a frequency, a single
moment, the sum of the errors, identifies the error value at that
known row. A transpose lift can copy its scaled value into every row.
All correct rows kill that extra value by the factor $\zeta-\alpha_j$.
The general argument uses $m$ moments to achieve the same effect for
up to $m$ simultaneous errors. No search for bad rows is done on the
input.

\paragraph{Accounting.}
Suppose each input row has $X_0$ scalars, including all labels, and
a weighted sum of queries has rate at most $C_0$. Prediction on all
rows has cost at most $rX_0((2g+1)(C_0+2)+2)$. Even if we recompute
the compressed arrays for the two expansions, \eqref{eq:cubic} uses
at most seven predictions, six sets of $m$ row basis changes, and
further dense maps and linear combinations. An upper bound per
original scalar is
\begin{equation}\label{eq:repaircost}
  7\big((2g+1)(C_0+2)+2\big)
     +\frac{6me+6mr+10m+2m^2+5r}{r}.
\end{equation}
For the last numerator, charge the four compressions and two
expansions by the dense-map rule, two $m$-by-$m$ maps, two
subtractions of spectral arrays, the scalings before inversion and
the final combinations. This is where a batch of $r\ge m^2$ copies
pays for the $m$ main axes in the basis change.

\section{Sharing a weighted sum of queries}\label{sec:route}
A direct application of all $Q_j$ would multiply the recursive
cost by $m$. Our goal is to pay for only a small number of transforms
per scalar for \emph{one} weighted sum. The method allows more
ordinary gates for mixing scalars. We will choose $m$ small enough
that even a polynomial in $m$ fits the budget.

\subsection{Changing addresses at two ends}
For a query $j$, the selected main axis and the $P$ auxiliaries give
a local address with $P+1$ coordinates. Position $0$ denotes the main
axis. A binary orthogonal matrix $S$ on these coordinates acts at
each of the $2i$ bit positions in parallel. It preserves the total
binary pairing and hence the normalized tensor Walsh matrix
$A_* = A^{\otimes(P+1)}$. Write $\mathcal P_S$ for the address
permutation sending data at $x$ to $Sx$. These permutations are just
rewirings of a circuit.

Give each label $v\in V$ its own $S_v$. With input label $v$ and
output label $w$, use the block
\[
    T_j(w,v)=\mathcal P_{S_w}^{-1} A_* \mathcal P_{S_v}
\]
on the selected axes, with identity on other main axes. Its diagonal
block $T_j(v,v)$ is $Q_j$. Left multiplication of both $S_v$ and
$S_w$ by the same orthogonal matrix does not change the block. For a
label matrix $D$ define
\[
    \mathcal T(D)_{wv}=D_{wv}\sum_j \lambda_j T_j(w,v).
\]
The desired operation is $\mathcal T(\Id)$. Linearity in $D$ will
let us exploit two types of matrices.

\paragraph{Low rank.}
If $D=L_1L_2$ with inner dimension $\rho$, first permute each input
label by its $S_v$ for the current $j$. Mix the labels by $L_2$,
perform $A_*$ on each of the $\rho$ results, mix back by $L_1$ and
undo the destination permutations. Repeat for every $j$ and combine
with the desired weights. Relative to the input size of \emph{one}
label, this costs at most
\begin{equation}\label{eq:rank}
 m\big(\rho(v_0+1)+\rho(P+1)(c+1)+v_0(\rho+1)+v_0\big)
     +v_0(m+1)
\end{equation}
gates per scalar, where $v_0=|V|$ and $\Wal_{2i}$ has rate at most
$c$. The $+1$ in $c+1$ pays for normalization. Dividing by $v_0$,
the recursive part costs at most $(P+1)(c+1)$ if $m\rho\le v_0$.

\paragraph{Separated directions.}
Let $A_0,B_0$ partition the local coordinate positions and let
$A_{A_0},A_{B_0}$ denote the partial normalized transforms applying
$A$ just at those positions. For each label allow a further
orthogonal matrix $R_v$. Put $U_v=R_v S_v$. Suppose that whenever
$D_{wv}\ne0$,
\begin{equation}\label{eq:sep}
 R_v=R_w,\qquad
 \operatorname{supp}(U_v e_0)\subseteq A_0,\qquad
 \operatorname{supp}(U_w e_0)\subseteq B_0 ,
\end{equation}
where $e_0$ is the binary unit vector at the main axis. Factor the
corresponding block into three operations in order of application,
\begin{equation}\label{eq:three}
 \mathcal P_{U_v}^{-1}A_{B_0}\mathcal P_{U_v},\qquad
 \mathcal P_{U_w}^{-1}\mathcal P_{U_v},\qquad
 \mathcal P_{U_w}^{-1}A_{A_0}\mathcal P_{U_w}.
\end{equation}
The intermediate permutations cancel and $A_{A_0}A_{B_0}=A_*$.
The equality of the two $R$'s gives precisely $T_j(w,v)$.

The first operation in~\eqref{eq:three} is independent of $j$ when
extended to the full set of main axes. To see this, its kernel
at addresses $x,x'$ is zero unless $U_v x$ and $U_v x'$ agree on
$A_0$. Such agreement forces the main entries to agree by pairing
with $U_v e_0$. If the main entries agree, erase them both. This
leaves the agreement test unchanged and also leaves both $B_0$
tuples unchanged, since $U_v e_0$ vanishes on $B_0$. Thus this
operation is the identity on the selected main axis tensored with
a fixed auxiliary operation. It can be computed using any one
main axis. The same argument applies to the last operation with the
roles reversed. For labels unused at an end use the identity there.

We can therefore perform all first operations once, then for each
output scalar mix at most $mv_0$ permuted scalars with coefficients
$D_{wv}\lambda_j$, then perform all last operations once. There is
no need to factor the coefficients within the support. This costs at
most $2(P+1)(c+1)+mv_0+1$ gates per scalar of the full row. The
absence of a factor $m$ on $c$ is essential.

\subsection{A low-rank matrix and overlapping covers}
Let $b$ be odd, let $q$ be a positive integer and use
$V=[q]^b$. Set $P=bq$ with auxiliary positions $(i,a)$ for a letter
$a$ at position $i$. Assume $0,\ldots,b$ are distinct in the field.
Write $d_v\in\F_2^{P+1}$ for the vector marking the $b$ letters
of $v$, with zero at the main position. Thus $d_v\cdot d_v=1$.
Use
\[
    S_v=\Id+(e_0+d_v)(e_0+d_v)^{\mathsf T}.
\]
It is symmetric and its square is the identity since $e_0+d_v$ has
even weight. It takes $e_0$ to $d_v$.

For labels $v,w$ let $C(v,w)$ count their equal positions. Define
\[
    D_{wv}=\prod_{\substack{1\le j<b\\j\text{ odd}}}
            \frac{C(v,w)-j}{b-j}.
\]
Each factor is the sum of $P+1$ separated terms, one constant
and one product of two indicator functions for each letter position.
Expanding gives a factorization with inner dimension
$\rho=(P+1)^{\floor{b/2}}$. The diagonal is one. Every nonzero entry
of $\Id-D$ has an even number of equal positions, so the two labels
differ at an odd number of positions.

\begin{lemma}\label{lem:cover}
For $v_0^2<2^d$ the matrix $\Id-D$ is a sum of at most
\[
    t=2^b(2^{2b}+1)d
\]
matrices satisfying~\eqref{eq:sep}, with a separate partition and
family of $R_v$ for each matrix.
\end{lemma}
\begin{proof}
Color the $P$ letter positions independently red or blue. For any
ordered pair, the event that all differing source letters are red
and all differing destination letters are blue has probability at
least $2^{-2b}$. With $(2^{2b}+1)d$ independent colorings the
probability of missing a given pair is at most $2^{-d}$, using
$(1-1/a)^{a+1}\le1/2$ for $a\ge1$. A union bound gives a family
hitting every pair. Assign each supported ordered pair to one such
coloring and to the set $I$ of its equal positions. Put the entire
coefficient at just this assigned entry in the corresponding matrix.
This prevents multiple counting in the overlapping cover.

For one class $(I,\text{coloring})$, take $A_0$ to consist of the
red letter positions outside $I$, with $B_0$ its complement including
the main position. Write $a$ for the indicator of $A_0$ augmented by
the main bit if needed to give it even weight. Let $u_v$ mark just
the letters of $v$ at positions of $I$. We may discard empty classes,
so $|I|$ is even. The vectors $a,u_v$ both have even weight and are
disjoint. The symmetric shear
\[
   R_v=\Id+u_v a^{\mathsf T}+a u_v^{\mathsf T}
\]
squares to the identity and is orthogonal. For an assigned pair
$(v,w)$, $u_v=u_w=u$ and $u\cdot d_v=u\cdot d_w=0$. Also
$a\cdot d_v=1$ and $a\cdot d_w=0$ by the coloring and odd number
of differences. Hence $R_vd_v=d_v+u$ lies in $A_0$ and
$R_wd_w=d_w$ in $B_0$, as required. The common letters may vary
within a class, since each endpoint computes its own $u_v$ and the
two agree on every assigned pair.
\end{proof}

\paragraph{Total for a weighted sum.}
Add the low-rank calculation of $\mathcal T(D)$ and the $t$ supported
calculations for $\mathcal T(\Id-D)$. For $m\rho\le v_0$,
\eqref{eq:rank} and the separated-direction cost give
\begin{align}
  C_0+2 &\le D_0+(1+2t)(P+1)(c+2),\label{eq:weighted}\\
  D_0 &=(v_0+1)+m(\rho+1)+m+(m+1) \nonumber\\
      &\hspace{2em}{}+t(mv_0+1)+(t+1)+1+2 .\nonumber
\end{align}
Here we charge $t+1$ for summing the classes and one for adding the
low-rank result. All relabelings are fixed circuit connections.
The RAM program will access them via explicit wire numbers.

\section{The first recurrence}\label{sec:scale}
We prove Theorem~\ref{thm:walsh} by strong induction on $z$,
simultaneously for all $h\le 2^{2z}$ in the given field whenever
the required distinctness holds. Write
\[
   b=2\floor{\floor{\sqrt z}/8}+1,\qquad
   T_0=2^b,\qquad u=2^{b^2}.
\]
If $b<31$, write $r_0=\floor{\sqrt z}\le119$. Then
$z+2\le r_0^2+2r_0+2\le128r_0+8\le8(\floor{\sqrt{256z}}+1)$.
The elementary rate $3h$ suffices, including $h=0$.

Suppose $b\ge31$. We have $4(b-1)\le\floor{\sqrt z}<4(b+1)$,
so $z\ge14b^2$.
Let $y=z-b^2$. If $h\le2^{2y}$, use induction at $y$. Otherwise
choose the parameters in Table~\ref{tab:scale}. These are parameters
of the circuit proof. They are not computed by the RAM.
\begin{table}[ht]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value\\
\midrule
Main axes and auxiliary axes & $m=u^2+1,\quad P=bq$\\
Alphabet and number of labels & $q=T_0^8,\quad v_0=q^b=u^8$\\
Rows and reserved bits & $r=4u^4,\quad a_0=12b^2+2$\\
Prediction parameters & $k=2u,\quad d_1=4b^2+6,\quad g=kd_1$\\
Cover parameters & $d_2=16b^2+1,\quad t=2^b(2^{2b}+1)d_2$\\
\bottomrule
\end{tabular}
\caption{A step from $z$ to $y=z-b^2$. The two uses of $d$ in
Lemmas~\ref{lem:mask} and~\ref{lem:cover} take $d_1$ and $d_2$,
respectively.}\label{tab:scale}
\end{table}

Indeed $m$ is odd, $m^2\le r$, $2m\le k^2$, $16r=2^{d_1}$ and
$v_0^2<2^{d_2}$. As $P+1\le T_0^9\le T_0^{10}$,
$\rho\le u^5$ and $m\rho\le u^8=v_0$. Further,
$r v_0=2^{a_0}$ exactly. Since $z\ge14b^2$ and $h>2^{2y}$,
we have $b\le r\le u^8\le h$ and $a_0\le u^8\le h$.
Thus the field condition supplies all the distinct integers used in
interpolation, moments and label factors, as well as an inverse of
two. Choose $i$ and the residual width $f$ by division,
\[
  h=a_0+(m+P)2i+f,\qquad 0\le f<2(m+P).
\]
Since $u^2(2i)\le h\le u^2 2^{2y}$, induction applies to both
$i$ and $2i$ with rate $c=C(y)$. Use the $a_0$ reserved bits as
the independent rows and labels, and perform the main calculation
for each fixed value of the $f$ remaining bits. No copies of a
different input are needed.

Substitute \eqref{eq:weighted} and $e=(m+P)(c+2)$ into
\eqref{eq:repaircost}. As $32b^2+2\le T_0$ by induction, we have
$t\le T_0^4$ and $g\le uT_0$. Using $m\rho\le v_0$ gives
$D_0\le16mv_0t$. Since $m^2\le r$, the part independent of
$c+2$ is bounded by
\[
  7((2g+1)D_0+2)+6m+10+2+5 \le512gmv_0t\le u^{12},
\]
where we used $m\le2u^2$ and $1024T_0^5\le u$. The coefficient of
$c+2$ is at most
\[
  7(2g+1)(1+2t)(P+1)+6(1+P) \le128gt(P+1)\le uT_0^{15}.
\]
Apply elementary transforms on the reserved and remaining bits and
scale once. The total rate is at most
\begin{equation}\label{eq:rec}
    u^{12}+3a_0+3f+1+uT_0^{15}(C(y)+2).
\end{equation}
The first four terms are at most $u^{14}\le2^z$ since $a_0\le u^8$,
$P\le u$ and $f<2(m+P)$. For $Z=\floor{\sqrt{256z}}$ and
$Y=\floor{\sqrt{256y}}$,
\[
  256b^2<(Z+1-Y)(Z+1+Y),\qquad Z+1+Y\le128(b+1).
\]
Thus $Z-Y>2b^2/(b+1)-1>2b-3$, so $15b+3\le8(Z-Y)$.
Since $C(y)+2\le4C(y)$ and
$y+b^2=z$, the last term in~\eqref{eq:rec} is at most $C(z)/2$.
Also $2^z\le C(z)/2$. This proves the induction. Taking
$z=\floor{\floor{\log h}/2}+1$ gives $2^z\le2\sqrt h$ for $h\ge1$
and completes the proof of Theorem~\ref{thm:walsh}.\hfill$\square$

\section{Recursive evaluation of weighted sums}\label{sec:commutator}

The circuit above pays for an entire partial transform at each end of
every class. This gives a useful bound with moderate constants, but
requires small alphabets and many classes.
We now let the alphabet grow much faster. We replace the two partial
transforms by weighted sums on fewer axes. Those sums in turn can
be evaluated by the same method, down to constant size.

For the rest of this section all axes have the same even width $f=2i$.
Let $H_j$ denote the normalized transform $A$ of Section~\ref{sec:walsh}
on axis $j$ only, $H_C=\prod_{j\in C}H_j$ and $H_\varnothing=\Id$.
The $H_j$ are commuting involutions. Our target for an arbitrary
vector $\lambda$ of field scalars is
\[
                    G_\lambda=\sum_{j=1}^{m}\lambda_j H_j .
\]
Here the main axes are unaccompanied by auxiliary transforms.
We use the term \emph{pencil} for this weighted sum. We will apply
many pencils to the same data in sequence. To account for reuse,
we specify exactly which additional arrays are present between calls.

\subsection{A polynomial for conjugation}

We first give a general principle. We will use the degree-two
case, with an additional step to select a different transform in
each block of a matrix.

\begin{lemma}\label{lem:comm}
Let $B=\sum_{j\in C}H_j$. Suppose a matrix $M$ is a sum of matrices
each commuting with all but at most $l$ of the $H_j$ for $j\in C$.
The exceptions can be different in each summand. In odd
characteristic with $0,\ldots,2l$ distinct there is a polynomial
$P$ of degree at most $2l$ such that
\[
 H_C M H_C = P(\mathcal D)(M),\qquad \mathcal D(Y)=BY-YB .
\]
If $B,M$ have rates $p,c'$ respectively, the left side can be
implemented at rate at most $8^{2l+2}(p+c'+2)$.
\end{lemma}
\begin{proof}
Use the common eigenbasis of Lemma~\ref{lem:axis}, taking identities
on all other indices. Write $a,b$ for the numbers of negative
eigenvalues among the coordinates in $C$ at a row and column
respectively. An entry of a summand can be nonzero only when the
signs on every commuting coordinate agree, since otherwise
commutation equates the entry with its negative. Thus $\abs{a-b}\le l$
on the support of $M$. In this basis $\mathcal D$ multiplies an entry
by $(|C|-2a)-(|C|-2b)=2(b-a)$, and conjugation by $H_C$ multiplies
it by $(-1)^{a+b}$. Interpolate $P(2k)=(-1)^k$ for $-l\le k\le l$.
The nodes are distinct. The two multipliers agree on the support,
which proves the identity in every basis.

Use a nested interpolation starting from zero with at most $2l+1$
steps $Y\gets BY-YB-\alpha Y+\beta M$. To apply a step to an input,
one can use three calls of the previous $Y$, two of $B$, one of
$M$ and three scalar combinations. A zero output costs at most
one gate per scalar, so the asserted bound follows by induction.
This evaluation stays in the original coordinates. In particular,
neither spectral conversion occurs in the circuit.
The same construction works on linearly encoded copies when both
operations preserve the encoding. In that case rates are per stored
scalar, and the stated support hypothesis is on the ordinary matrix.
\end{proof}

For example, for $l=1$ the polynomial can be taken to be
$1-X^2/2$. An entry preserving the number of negative signs gets
multiplier one. Gaining or losing one negative sign gives multiplier
minus one. This small example also illustrates why a bandwidth bound
on the number of signs suffices even for a very large $C$.

\subsection{Selecting a different transform in each block}

Write $[A,M]=AM-MA$. A matrix is partitioned into equal square
blocks $M_{wv}$, with a label $v$ at the input and $w$ at the
output. We say its rate bound $c'$ permits \emph{arbitrary block
weights} when it applies also to $(a_{wv}M_{wv})_{wv}$ for every
matrix of field scalars $a$. There may be a different circuit for
each $a$. We will only use this property for circuits in which the
weights are built into scalar multiplications.

\begin{lemma}\label{lem:select}
Suppose $A_0,\ldots,A_{q-1}$ are commuting involutions of the block
size and the field is of odd characteristic with $0,\ldots,q-1$
distinct. Suppose the rate of $M$ is at most $c'$ with arbitrary
block weights. Let $u$ map each label to $[q]$. In block $w,v$,
suppose $M_{wv}$ commutes with each $A_x$ except possibly for
$x=u(v),u(w)$. If each of
\[
               B_0=\sum_x A_x,\qquad B_1=\sum_x x A_x
\]
has rate at most $p$, then $(A_{u(v)} M_{wv} A_{u(v)})_{wv}$
has rate at most $32(c'+p+1)$ with arbitrary block weights.
\end{lemma}

\begin{proof}
Define $(\mathcal D M)_{wv}=[A_{u(v)},M_{wv}]$.
For $s=u(v)$ and $t=u(w)$ with $s\ne t$ we have
\begin{equation}\label{eq:selectletter}
  [A_s,M_{wv}]=
  \frac{[B_1,M_{wv}]-t[B_0,M_{wv}]}{s-t}.
\end{equation}
Indeed the coefficient of $[A_s,M_{wv}]$ on the right is one,
the coefficient for $t$ is zero and all other commutators vanish.
If $s=t$, take just $[B_0,M_{wv}]$. Thus two commutators suffice
for the whole matrix. In each one use a copy of $M$ with the indicated
block weights, multiplied by any additional requested block weights.
The two products in a commutator use the same $B_i$ on all labels
so both give the required weighted blocks. They cost $2(c'+p)+1$
including the subtraction. Adding the two results gives
$\mathcal D M$ at rate $4(c'+p)+3$.

All commutations with the other $A_x$ persist by pairwise commutation
of the $A_x$. Apply the construction again. Since $A_s^2=\Id$,
\[
     A_s M_{wv} A_s=M_{wv}-(\mathcal D^2 M)_{wv}/2 .
\]
The total rate is at most
$c'+4(4(c'+p)+3+p)+3+1\le32(c'+p+1)$.
This proves the claim. The same argument applies on linearly encoded
copies when $M$ with any weights, and the two sums, take encoded
inputs to encoded outputs. Then we charge per stored scalar.
All identities hold on the underlying ordinary matrices.
\end{proof}

For example, let $q=5$, $s=1$ and $t=4$. Only terms $1$ and $4$
can contribute, with commutators $X$ and $Y$.
The two shared operations give $X+Y$ and $X+4Y$. The combination
$(4(X+Y)-(X+4Y))/3$ recovers $X$. In a different block the surviving
terms and the coefficients can both be different.

\subsection{Two representations of an array}
Take an odd $l$, an alphabet of size $q$, and the $v_0=q^l$ labels
of Lemma~\ref{lem:cover}. There are $P_0=lq+1$ auxiliary axes,
one for each letter slot and a spare, forming a set $D$. Each label
$v$ has direction $d_v$ on $D$ with the spare bit zero. For a fixed
main axis $j$, use the previous reflection
\[
    S_v=\Id+(e_j+d_v)(e_j+d_v)^{\mathsf T}
\]
on $j$ and $D$. It takes $e_j$ to $d_v$. As in
Section~\ref{sec:route} write $\mathcal P_S$ for its permutation of
addresses. For a label matrix $L$ let the block from $v$ to $w$ be
\[
  \mathcal T(L)_{wv}
    = L_{wv}\sum_j \lambda_j
        \mathcal P_{S_w}^{-1} H_{\{j\}\cup D}\mathcal P_{S_v}.
\]
Write $Z$ for $H_D$ acting on each label. Since the full local
transform commutes with the two permutations, we have
\begin{equation}\label{eq:pair}
  \mathcal T(\Id) Z = \Id_{\rm labels}\otimes G_\lambda,\qquad Z^2=\Id .
\end{equation}
Here and below identities on additional spectator coordinates are
implicit.

Store a pair $(X,ZX)$ between pencil calls. Decompose the label
identity as $L+\sum_\nu L_\nu$ using Section~\ref{sec:route} with
$b=l$. The matrix $L$ has a factorization of inner dimension
$\rho=(lq+1)^{\floor{l/2}}$, and each $L_\nu$ is supported on
a class of pairs specified below. Put $R=\mathcal T(L)$ and
$S=\sum_\nu\mathcal T(L_\nu) Z$. By~\eqref{eq:pair}, on input
$(X_0,X_1)=(X,ZX)$ compute
\[
          Y_i=R X_{1-i}+S X_i,\qquad i=0,1.
\]
Then $Y_0$ is the desired pencil on $X$ and $Y_1=Z Y_0$ since
$G_\lambda$ acts on the main axes only. There is no requirement
that $R$ and $S$ separately commute with $Z$. We have paid to
form $ZX$ just once for the whole sequence of calls.

Let $c$ bound the rate of one normalized axis. By the low-rank
calculation of Section~\ref{sec:route}, if
$m\rho(P_0+1)\le v_0$, the rate of $R$ is at most
\[
                        c+3m(\rho+1)+1.
\]
Indeed use~\eqref{eq:rank} with $P=P_0$ and $c$ in place of $c+1$
since normalization is included here. This can pay even for a
complete $(P_0+1)$-axis transform per query and rank index. We next
show how to avoid paying for so many axes on the covered terms.

\subsection{Localizing one class}

Assign the off-diagonal entries of $\Id-L$ to the $2^l$ classes
given by the set $I$ of equal letter positions. By the factorization
in Section~\ref{sec:route}, only classes with even $|I|$ can be
nonzero. No coloring is needed. Fix such a class. Let $a$ mark
\emph{all} letter slots outside $I$, using the spare for an extra
bit if necessary to make its weight even. Let $u_v$ mark the letters
at positions of $I$. Apply the shear
\[
                 R_v=\Id+u_v a^{\mathsf T}+a u_v^{\mathsf T}
\]
on auxiliaries at each input label and undo it at the output.
It is orthogonal as in Lemma~\ref{lem:cover}. On a supported pair
the shears coincide. Both $a\cdot d_v$ and $a\cdot d_w$ are one
since the distance is odd. The common letters cancel at both ends.
Orthogonal conjugation of a reflection transforms its defining
vector by the same change of basis. In these coordinates the new
directions $x=d_v+u_v$ and $y=d_w+u_w$ have disjoint supports,
each contained in the letters of its label. Let $C_v$ consist of
all $l$ slots of $v$, including the common ones. Then $x$ is
supported in $C_v$ and $y$ outside it. The shear commutes with $H_D$.
Let $P_x,P_y$ denote the permutations for the reflections in
$e_j+x,e_j+y$. Their dependence on $j$ is implicit.
For this pair and query the target term of $\mathcal T(L_\nu)Z$,
apart from its scalar coefficient, is
\[
   P_y^{-1} H_{\{j\}\cup D} P_x H_D=P_y^{-1}P_x H_j .
\]
Abbreviate $C=C_v$. We have
\begin{equation}\label{eq:middle}
          P_y^{-1}P_x H_j= H_C \big(P_y^{-1} H_j P_x\big) H_C .
\end{equation}
Indeed $P_y$ fixes the $C$ coordinates and acts only on the
complement. Also $P_x$ is orthogonal on $\{j\}\cup C$ and fixes
its complement, so it commutes with $H_jH_C$. Move the leftmost
$H_C$ past $P_y^{-1}$ and then commute $H_jH_C$ past $P_x$.

Let $M$ be the matrix summing the parenthesized terms of
\eqref{eq:middle} with the specified coefficients and label blocks.
Its rate is at most $c+mv_0+1$. To see this, write
\[
      P_y^{-1} H_j P_x
        =(P_y^{-1}P_x)\,(P_x^{-1}H_jP_x).
\]
The transform on the right acts on auxiliaries only and is independent
of $j$. This follows from the kernel argument for~\eqref{eq:three}
with only the main slot transformed, since $P_x$ takes the main
direction into $C$. It is one axis transform up to permutations,
applied once per source label. The remaining permutation depends on
both labels and $j$. Each output scalar mixes at most $mv_0$
permuted entries.
In fact this rate allows arbitrary block weights. Simply include
each extra weight in the coefficients of the mixture.

For each position $i$, let $A_x$ act on the letter slot $(i,x)$
by $H_{(i,x)}$. In a block from $v$ to $w$, the middle operator
commutes with these transforms except possibly at $v_i,w_i$, since
the two reflections fix all other slots at that position.
Use Lemma~\ref{lem:select} with $u(v)=v_i$. Both sums in the lemma
are pencils on $P_0$ axes, with weights zero away from position $i$.
Apply them independently for each fixed main address and label.
Let their common rate bound be $p$. The lemma conjugates every
block by the transform at the source letter of position $i$.
This preserves the required commutations at every other position,
since all the single-slot transforms commute. Conjugate in this way
for all $l$ positions. By~\eqref{eq:middle} the resulting blocks are
exactly the required ones, up to the two shear permutations.

Starting at $c'=c+mv_0+1$, after $j$ positions the rate with
arbitrary block weights is at most $64^j(c'+p+1)$ by induction
from the factor $32$ in the lemma. Thus one class costs at most
\[
                    64^l(c+mv_0+p+2).
\]
For fixed $l$ the coefficient of the smaller pencil cost is a
constant even with an arbitrarily large alphabet.

\subsection{Accounting across all pencil sizes}

Here is a precise formulation of the extra arrays. For each main
address let the ordinary input have a row index in a set of size $r_0$.
Choose a fixed matrix $T$ of $w_0$ rows and $r_0$ columns. Store
the $w_0$ linear combinations given by $T$. Every original row must
be selectable among these rows. A pencil acts independently on the
original rows. Its circuit takes the encoded input to the encoding
of the new rows, charging the rate per stored scalar. An ordinary
operation on main coordinates can be repeated on every stored row
because it commutes with the encoding.

At one reduction the deeper row coordinates have their own encoding.
The new ordinary row index consists of the deeper ordinary row, the
label and the auxiliary address. The new stored index consists of
the deeper stored row, the label, the auxiliary address and one bit
choosing the member of the pair. The encoding applies the deeper
one and forms the pair above. All of $R$, $M$, the shear permutations
and the scalar combinations act independently of deeper coordinates,
and so preserve the deeper encoding. The smaller pencil preserves
it by its own guarantee. This justifies using Lemma~\ref{lem:select}
on encoded data. The pair calculation then reestablishes the full
encoding. Both members cost the same amount, so dividing by the
number of stored scalars leaves the rate of a single member.

\begin{lemma}\label{lem:pencil}
Suppose $0<m\le 2^a$, the characteristic is odd and the integers
$0,\ldots,2^a$ are distinct. Let $c$ be a rate bound for a normalized
axis of $f$ bits. Put
\[
   U_a=2^{\floor{a/2}},\qquad L_a=\bits(a).
\]
There is an encoding, independent of the pencil weights, satisfying
\[
  r_0=2^e,\quad e\le U_a(f+1),\qquad
  r_0\le w_0\le 2^{L_a}r_0 .
\]
Preparing it costs at most $U_a c$ per stored scalar. Every pencil
has rate per stored scalar at most
\begin{equation}\label{eq:smaller}
         D(a,c)=2^{512L_a}(c+2^{8a}) .
\end{equation}
\end{lemma}

\begin{proof}
Use strong induction on $a$. If $a<256$, use a single row and
the identity encoding. The direct sum of $m$ weighted transforms
has rate at most $m(c+2)+1\le D(a,c)$. Otherwise put
\[
 l=31,\quad b=\floor{a/8},\quad q=2^b,\quad
 a'=\floor{a/2}.
\]
Then $P_0+1=31q+2\le2^{b+5}\le2^{\floor{a'/2}}$.
The field supplies distinct images through $31$, $q$ and $2^{a'}$.
Also
\[
   m\rho(P_0+1)\le 2^{a+16(b+5)}\le 2^{31b}=v_0 .
\]
Use induction at $a'$ on $P_0$ axes.
The new row index requires another $31b+P_0 f$ bits.
Both $31b$ and $P_0$ are at most $2^{\floor{a'/2}}$,
and $2U_{a'}\le U_a$. The stored-to-ordinary ratio doubles, with
$L_{a'}+1\le L_a$. The preparation rate is at most
$(U_{a'}+P_0)c$ by first using the deeper encoding on each separate
label and address, then performing $P_0$ transforms for the extra
member of the pair. Copying an existing scalar uses the same wire.

There are $t=2^{31}$ classes. The rate bound just proved
for a reduction, including additions, is
\begin{equation}\label{eq:smallerstep}
   c+3m(\rho+1)+1+
   t\,64^{31}\big(D(a',c)+c+mv_0+2\big)+t+2 .
\end{equation}
For a numerical check put $u=2^{512L_{a'}}(c+2^{8a})$.
It bounds $c,D(a',c),m,m\rho,mv_0$ and one. Thus
\eqref{eq:smallerstep} is at most $(t+1)2^{200}u$.
Finally $232+512L_{a'}\le512L_a$,
which gives~\eqref{eq:smaller}. This proves all the claims,
including the cost of every intermediate representation.
\end{proof}

\section{The sharper recurrence}\label{sec:strong}

\begin{theorem}\label{thm:strong}
Over any finite field with $0,\ldots,h$ distinct, if $h\le 2^{2z}$,
the rate of $\Wal_h$ is at most
\[
                   C_*(z)=2^{z+2^{18}\bits(z)^2}.
\]
For $h$ tending to infinity this gives size
$2^h\sqrt h\,2^{O((\log\log h)^2)}$.
\end{theorem}

\begin{proof}
Write $j_z=\bits(z)-1$. For induction use
\[
  D_z=64\bits(z)+\floor{\frac{z}{2^{\max(j_z-5,0)}}},\qquad
  S_z=2^{z+2048\bits(z) D_z}.
\]
The floor term is less than 64, so $D_z\le128\bits(z)$ and
$S_z\le C_*(z)$. We prove a rate bound of $S_z$ by strong induction.
For $z<64$ the elementary $3h$ suffices.

Otherwise take $u=\floor{z/32}\ge2$ and $y=z-u$.
Then $D_y+1\le D_z$. Indeed, if $j_y<j_z$ this follows from the
bound of 63 on the second term. In the other case the denominator
is unchanged and $u\ge2^{j_z-5}$. In particular $S_y\le S_z$.
If $h\le2^{2y}$ simply use induction at $y$. In the remaining case put
\[
     U=2^u,\quad a=2u,\quad m=U^2,\quad r=m^2,\quad
     k=2U,\quad d=4u+4,\quad g=kd .
\]
Thus $k^2\ge2m$, $2^d=16r$ and $4u+U\le r\le2^{2y}<h$.
The field supplies the distinct integers through $r$, hence also through $2^a$.

Choose the largest even $f=2i$ that fits in
\begin{equation}\label{eq:widths}
      h=4u+U+(m+U)f+t,\qquad 0\le t<2(m+U).
\end{equation}
Since $mf\le2^{2z}$, the widths $i$ and $f$ are at most $2^{2y}$.
By induction each unnormalized transform has rate at most $c=S_y$,
where $c\ge 2^{8a}$ since $y\ge16u$.

\paragraph{Allocation.}
Use $m$ main axes of $f$ bits each. Here the queries are $H_j$
themselves, with product the normalized transform on all the main
bits. Either parity of $m$ works. Reserve $4u$ bits for the $r$
independent rows used in prediction and correction. By
Lemma~\ref{lem:pencil}, at most $U(f+1)$ more bits are required to
supply the ordinary rows of its encoding. Use this many of the
available bits as needed. The $t$ residual bits and any unused
portion of the allocation just index independent copies. This works
exactly since every ordinary row count in that lemma is a power of
two. Encoded rows beyond the ordinary ones are produced by gates.

\paragraph{Main transform.}
Use the prediction and correction of Section~\ref{sec:walsh},
taking the identity on the ordinary row index of the encoding in
the spectral basis. The spectral signs and all the arguments after
Lemma~\ref{lem:axis} apply with $P=0$, since they require just
commuting involutions, their signs and their product.
Write
\[
   p=2^{\bits(a)},\qquad W=2^{512\bits(a)}(c+1+2^{8a}).
\]
For each of the $r$ rows use the encoding of
Lemma~\ref{lem:pencil} with normalized transform rate $c+1$.
Prepare it once at the beginning of the polynomial evaluation.
Each step of Horner's rule evaluates a pencil at rate $W$ on the
stored scalars and combines the result with a multiple of the
encoded original input, maintaining the encoding by linearity.
Select the ordinary output rows and apply the final sign. Including
the initial zero, the cost per ordinary scalar of one prediction is
at most
\[
        Q=p\big(U(c+1)+(2g+1)(W+2)+1\big)+1 .
\]
This charge includes preparing the encoding anew for each prediction.
Use~\eqref{eq:repaircost} with prediction cost $Q$, basis rate
$e=m(c+2)$ and $r=m^2$. The main transform has rate at most
\[
                        7Q+6(c+2)+6m+17.
\]

\paragraph{Remaining bits and total.}
Now transform all the bits outside the main axes. By~\eqref{eq:widths}
these can be grouped as $4u+U+t$ separate bits and $U$ more axes of
width $f$, independently of their earlier use. Elementary butterflies
and the induction circuits therefore suffice. Including two scalings
to undo normalizations on the two groups of axes, the additional
rate is at most
\[
             3(4u+U+t)+U(c+1)+2.
\]
To check the sum, put $L=2^{512\bits(z)}$. We have
$p\le L$, $g\le16UL$, $W\le3Lc$ and $U\le m\le c$.
In particular
\[
    U(c+1)+(2g+1)(W+2)+1
       \le 2Uc+33UL\cdot 5Lc+1\le170UL^2c .
\]
Using $u\le U$ and $t<2(m+U)$, the total rate is at most
\[
    2048L^3 Uc\ \le\ 2^{2048\bits(z)}2^u S_y\ \le\ S_z ,
\]
where the last step uses $D_y+1\le D_z$ and $u+y=z$.
This closes the induction. Taking $z=\floor{\floor{\log h}/2}+1$
for $h>0$ gives the stated asymptotic size.
\end{proof}

\section{A uniform construction of all tables}\label{sec:tables}
The proof above uses arbitrary field coefficients, permutations and
choices from finite sets. We now explain why the time guarantee is for
a uniform algorithm. The RAM searches for a circuit \emph{by size},
so it has no need to compute the parameters of the circuit proof, or
even to know the threshold where that circuit beats a butterfly.

\subsection{Circuit description and search}
Compute $K$ by starting at one and, on each of $n$ iterations,
incrementing while the power of two at the current exponent is at most
$n$. Then try $i=1,\ldots,K$ and retain the greatest index passing
$i2^{8i}\le K^2$, with initial value zero. The largest trial is at
most $2^{9K}<2^w$. These loops take $O(N)$ steps. Compute
\eqref{eq:params} by word arithmetic in the large branch. Put
\[
   D=128W,\qquad U=2^D,\qquad U^{1024}\le 2^K=N .
\]
All scalar table arguments will be in $[U]$. Choose the least prime
$p$ with $s<p\le 2s$ by trial division. Existence is Bertrand's
postulate. Find $s^{-1}\bmod p$ by trying residues.

Allow $G=3sh$ gates. Number the wires $0$ for zero, $1$ to $s$
for the inputs, then $s+1+j$ for gate $j$ starting at $j=0$.
Use $S=s+1+G\le M$ slots, each of $\delta=8h$ bits, per column.
Indeed $s\ge16$ and $h<s$ give $S\le s^3$. All valid indices
and coefficients fit since $M<2^\delta$ and $p\le2s$. The five
columns of a description contain two input indices and two
coefficients for each gate, and one output index for each of the
$s$ outputs. Unused slots can be zero. With $\tau=S\delta$, we have
$5\tau\le40W<D$. A whole description is below $U$.

For gate count $g\in[0,G]$ check a description
$c<2^{5\tau}$ by the following finite predicate.
\begin{enumerate}
\item Require each gate input index to precede its gate, and every
      output index to be less than $s+1+g$.
\item For every $x<2^\tau$ there must exist a $y<2^\tau$ as follows.
      Take the first $s$ fields of $x$ reduced modulo $p$ as input.
      In $y$ require the zero wire and the input fields, each gate
      equation reduced modulo $p$, and equality at the output wires
      to the direct Walsh sums reduced modulo $p$. Check all equations
      by extracting $\delta$-bit fields. Use
      $1+(p-2)(\sum_\nu i_\nu j_\nu\bmod 2)$ for the sign of
      entry $(i,j)$ with index bits $i_\nu,j_\nu$.
\end{enumerate}
For an ordered circuit all used fields of a valid trace are forced
by induction on gate number. Every field vector has an input encoding.
Thus the predicate implies correctness on all inputs, and conversely
canonical residues supply a trace for every input to a correct
circuit. Coefficients can be arbitrary $\delta$-bit integers interpreted
modulo $p$. Select the least feasible $g$ and then the least accepted
description for that $g$. A butterfly guarantees feasibility. Since
$p>s>h$, Theorems~\ref{thm:walsh} and~\ref{thm:strong} apply. The selected size
therefore satisfies
\begin{equation}\label{eq:select}
     g\le s\min\{3h,C(z),C_*(z)\}\qquad (h\le2^{2z}).
\end{equation}
Even if the second bound exceeds $G$, the first bound suffices.

\subsection{Bounded calculations, including invalid arguments}
Here are precise ways to implement these predicates and lookups. Use
a fixed expression language with variables, constants below $256$,
the constant $U-1$, binary arithmetic and sums. Values are in $[U]$.
After each binary operation reduce modulo $U$. Subtraction is
truncated, quotient and remainder take the second operand plus one
as divisor, and a power operator on $x$ returns $2^{x\bmod D}$. A
bounded sum with bound $b<U$ evaluates its body at $0,\ldots,b-1$,
reducing after each addition. This convention makes the expressions
safe even at unneeded table entries and on malformed descriptions.
Ordinary division by positive $v$ uses second operand $v-1$.
Use less-than, comparison to zero and arithmetic on indicators to
form predicates. A universal test checks for zero counterexamples.
An existential test checks for a positive count. These counts are at
most the bound of the sum and never wrap. The least solution to a
nonempty predicate on $[b]$ is the number of $i<b$ strictly smaller
than every solution. This implements the searches above using only
bounded sums. On a failed ordering test no meaning is required of
the trace check. The conjunction still returns false.

Each leaf has depth one. Each operation, power or sum has depth two
plus the maximum depth of its arguments, including the sum body.
For $D\ge8$ a term of depth $d$ can be computed in at most $U^d$
steps. Compile recursively in the fixed source, with one scratch
cell and scoped registers holding saved results and loop indices.
For example, for a sum, compute the bound, save it, set the cell to
zero and repeat, saving the old partial sum before evaluating the
body into the cell. Then store the reduced addition. With child
depth at most $j$, the bound, at most $U$ evaluations of the body
and the instructions for the loop cost at most
$(U+1)(U^j+64)\le U^{j+2}$. Binary and power operations fit the
same bound. A leaf needs at most $U$ steps. The unreduced arithmetic
uses values below $U^2$, with divisors at most $U$ and shifts below
$D$. These all fit by~\eqref{eq:room}. This is compilation of fixed
expressions with finite register demands. The recursion in the
circuit proof generates no runtime stack.

On valid arguments a field extraction is
$\floor{x/2^{ij}}\bmod 2^j$ for field $i$ of width $j$.
Assemble fields by summing their products with $2^{ij}$.
The required field positions in a circuit column are below $\tau$,
and all five columns occupy fewer than $D$ bits. The ordered
indices ensure that a trace is only read within its slots. Products
and sums for a gate on candidate fields are below $2^{2\delta+1}$,
and a direct Walsh sum of canonical products is below $s p^2$,
both below $U$. The other search bounds are at most $2^{5\tau}$
or $2s+1$, also below $U$. Thus reductions in the expression
language preserve the intended values on every required case.

\subsection{The table library}
Use one bank per function in Table~\ref{tab:books}. Each function
is filled for all $U^4$ indices $x+U(y+U(z+Uu))$ for $x,y,z,u<U$.
Unused arguments are set to zero when reading. The field extraction
and assembly formulas suffice for the lane operations and the piece
permutations. For exclusive-or use sums of pairs of bits modulo two,
then assemble the result. This uses no extra machine instruction.
\begin{table}[ht]
\centering
\begin{tabular}{@{}clc@{}}
\toprule
Bank & Function & Expression depth\\
\midrule
10 & Packed gate on two coefficients and two words & 23\\
11 & Scale and apply column signs to a frequency row & 37\\
12 & Permute blocks within a row by exclusive-or & 33\\
13, 14 & Spread lanes and shrink lanes & 15, 19\\
15, 16 & Reduce and split records, reassemble records & 29, 29\\
17 & Extract the tags of a word & 23\\
18 & Permute a row of pieces according to the tag string & 31\\
19, 20 & Tag frequency and starting offset & 19, 15\\
21 & Internal inversion count on $M$ short fields & 19\\
22, 23 & Update record residues and batch counters & 41, 23\\
\bottomrule
\end{tabular}
\caption{Uniform table construction. Only the loose common bound
$512$ is used in the analysis.}\label{tab:books}
\end{table}

For example, if $z_i$ are the $M$ tags and $y_i$ the $a$-bit pieces,
write $f_{j,i}=\sum_{l<i}[z_l=j]$ and $o_j=\sum_l[z_l<j]$.
The middle lookup forms
\[
     \sum_{j<s}2^{a o_j}
        \sum_{i<M}2^{a f_{j,i}}[z_i=j]y_i .
\]
The nonzero contributions occupy distinct fields in stable order.
The exponents are at most $Ma=W$, and the result is below $2^W$.
The internal count for width $j\le3h$ is the double sum of the
pair indicators with extracted fields. It is at most $M^2$.
The other valid assembly widths are at most $3W$, and field products
in the modular lane operations have operands below $2^\delta$.
These bounds also account for the intermediate shifts, additions
and multiplications. The formal program treats whole lists longer
than a word only as mathematical specifications of the individual
word accesses.

In the fixed source, the fourteen expressions setting registers
$8$ through $21$ have respective depths
\[
  57,\ 33,\ 121,\ 107,\ 3,\ 5,\ 7,\ 3,\ 5,\ 9,\ 7,\ 5,\ 9,\ 3 .
\]
The first four find the prime, inverse, gate count and description.
The rest give the layout constants. The depth bound for these and
all fourteen tables follows by the syntax above and is checked on
the actual expressions. Only the vector program uses the last two
tables, described in Section~\ref{sec:vector}. Each setup calculation costs at most
$U^{512}\le N$. Each table costs at most
$7+2U^4+U^4(U^{512}+64)\le80N$, including decoding its four
arguments. Lookup indices are below $U^4\le N$ and extraction of
the circuit instructions from the description costs a constant
number of word operations per gate. This proves that the entire
preprocessing uses $O(N)$ time and space, including tests of
unsuccessful candidates.

\section{Completing the RAM bound}\label{sec:time}
\subsection{The binary branch}\label{sec:small}
When $h<64$ use a separate implementation of binary partition,
including for $n=0$. This keeps the program uniform even on the
large initial range where~\eqref{eq:params} would be inappropriate.
Let
\[
  l_0=\floor{\sqrt{K+3}}-1,\quad R=2^{l_0},\quad
  D_0=R^{l_0},\quad T_0=R^{l_0+1}.
\]
The search for $l_0$ starts at one and tests the defining square
inequality for at most $K$ increments. We have $l_0\ge1$,
$l_0^2\le K$, $K\le l_0^2+4l_0$ and $RT_0\le4N$. Process all $K$
bits in strips of up to $l_0$ bits each, from low strips to high
strips. Each strip uses the same regrouping scan as before. Process
its bits one at a time from high to low in each parent.

A packet holds at most $l_0$ records, each in $[R]$. To encode a
packet of length $j$, add the sentinel $R^j$ above its base-$R$
digits. For each threshold $a<R$ and $z<T_0$, fill a table entry
at $aT_0+z$ in increasing $z$. It gives both fragment lengths,
the packed low fragment of records below $a$, the packed high
fragment with $a$ subtracted, and the number of high-before-low
pairs. Interpret $z<R$ as empty. Otherwise prepend $z\bmod R$ to
the packet for $\floor{z/R}$. This updates the corresponding packed
fragment by multiplying by $R$ and adding the new digit. Increment
its length and, if prepending a high record, add the old low length
to the pair count. This recurrence works on all indices, and
recovers the intended packet whenever a sentinel was supplied.
The five arrays occupy at most $4N$ cells each. Packed fragments
are below $D_0\le N$, and internal counts are at most $l_0^2$.

With $e>0$ unresolved bits use threshold $2^{e-1}$. Copy the parent
and process $\floor{c/l_0}+1$ packets for a parent of size $c$,
including an empty last packet if needed. Append each fragment by
the two-store rule of Section~\ref{sec:move} in base $R$ and charge
the internal count plus the product of the earlier high length and
the new low length. This is~\eqref{eq:cross} for two tags. All
intermediate count additions are bounded even by the loose
$4N^2<2^w$. At each level the packet count is at most $N/l_0$ plus
the number of parents. In one strip the parent counts double from
one level to the next and sum to less than $N$ because each final
child is nonempty and there are at most $N$ such children. This
gives $O(N)$ time per strip and $O(Nl_0)$ total time.

\subsection{Time and memory accounting}
We give more detailed operation counts to connect the asymptotic
argument to~\eqref{eq:quartic}. These are upper budgets for the
syntax of the accompanying programs. They include address
expressions, copying and loop costs. For example, a table entry
test is not a single instruction. The bounds of
Section~\ref{sec:tables} cover its compiled code.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lr@{}}
\toprule
Part of program & Budget\\
\midrule
Optional stable ranking with overhead & $3200N$\\
Binary table generation & $310N$\\
Binary strip including grouping & $681N$\\
Entire binary branch including searches, excluding ranking & $4400Nl_0$\\
\midrule
Large branch setup including searches and generation & $1500N$\\
Bottom count and outer initialization & $260N$\\
Collect batch tags & $60s$\\
One transposition (two circuits) & $600s+400g$\\
Complete batch reordering & $1600s+800g$\\
Scan child intervals and append, per batch & $620s$\\
Whole parent, per batch including its share of copying & $2800s+800g$\\
One entire digit level, excluding enclosing loop & $(N/M)(3000s+800g)$\\
\bottomrule
\end{tabular}
\caption{Selected nested budgets. A containing row already pays for
its subroutines. The gate count of the selected circuit is $g$.}
\label{tab:cost}
\end{table}

For the binary branch, a table cell takes at most $72$ steps.
A parent of size $c$ takes at most $220(\floor{c/l_0}+1)$.
Including iteration over parents, a level with $p$ parents costs
at most $280(p+\floor{N/l_0})$. Grouping costs at most $110N$.
The geometric sum above gives the strip budget in
Table~\ref{tab:cost} with loop overhead. Each outer iteration costs
at most $720N$ and there are at most $l_0+4$ iterations.
By maximality of $h$,
\[
  K^2<(h+1)2^{8(h+1)},\qquad H\le9(h+1).
\]
If $h<64$ this gives $H\le576$. With ranking, $T\le7600Nl_0$,
so $T^4 H\le 2^{128}(n+1)^4 K^2$ as required.

For the large branch, put
\[
    z=\floor{\floor{\log h}/2}+1,\qquad X=2^z,\qquad
    E=2^{\min\{96J,2^{18}J_*^2\}},\qquad
    R_0=\ceil{(K-3h)/L}.
\]
Here $4h\le H\le18h$, by $h2^{8h}\le K^2$ and the upper bound on
$H$ above. Thus $2z\le\floor{\log H}$, so $256z<144J^2$ and
$\floor{\sqrt{256z}}+1\le12J$. Also $\bits(z)\le J_*$.
This gives $g\le sXE$
by~\eqref{eq:select}. From the definition of $h$,
\[
 hB^4\le K^2 < 512hB^4,\qquad
 h\le X^2\le4h,\qquad K\le32 B^2 X.
\]
Equation~\eqref{eq:room} gives $R_0\le2^{18}B$. Also
$R_0 L\le2K$ and $h\mid L$.

There are $N/M$ batches per level, summed over all parents. In
Table~\ref{tab:cost} the parent budget includes the full scratch
copy and the clear operation. Each batch includes the extraction
of the complete tag word, three local reordering passes, two
transpositions, the internal count, the two extra zero writes, and
the scan of at most $s$ children with at most $2s$ windows in all.
The two circuits within one transposition include a copy in, a list
of $g$ packed gates and a copy out each. Denote the level budget by
$T_*=(N/M)(3000s+800g)$. Allowing $60$ more steps per level,
\[
  (T_*+60) B \le 4096 N X E.
\]
This follows from $M=sB$, $B\le N$, and $XE\ge1$. Thus
\begin{align*}
 R_0 (L/h)(T_*+60)
   &\le \frac{2K}{h}\frac{4096 N X E}{B}
    \le 2^{20}N B E .
\end{align*}
Including all other costs gives
\begin{align*}
 T &\le 3200N+1500N+260N+
 R_0\big(180N+(L/h)(T_*+60)+40\big)\\
   &\le 2^{28}N B E .
\end{align*}
Here $180N$ covers the stable regrouping and level setup for a strip,
and the outer loop is charged separately. Since $H\le18h$,
$N\le2(n+1)$ and $hB^4\le K^2$, this yields
\[
  T^4 H \le (n+1)^4 K^2 \cdot 2^{128} E^4
           \le (n+1)^4 K^2\,2^\Lambda.
\]
The budget $R_0(L/h)$ allows a full set of levels even for the short
strip at the top.

The program reuses memory between ranking, setup, parents and
strips. In the large branch it uses banks $0,1$ for ranks and
answer, $2$ for lengths, $3,4$ for streams and their scratch copy,
$5$ for the batch, $6$ for the running count, $7$ for circuit wires,
$8$ for the assembled tags, $10$ through $21$ for tables, $30$ for
the height search and $31$ for expression evaluation. Before the
tables are filled, bank $10$ also holds a search variable. The
binary branch uses banks $5$ through $9$ for its five table columns.
Ranking uses banks $2$ through $5$ as scratch and the counting
program initializes the cells it relies on. Each bank fits in $16N$
cells by the stream, table and wire bounds, even with the extra cells
in the append and extraction routines. All shifts in the counting
code have amounts bounded by $8K$ or by a single chosen representation
width below $w$. The bound $2^w$ also covers $4N^2$, all the setup
powers, table indices and unreduced products discussed above.
This proves the first two program claims of Theorem~\ref{thm:main}.

\subsection{Removing quotient and remainder}\label{sec:divide}
Here we use $8w$-bit words. All inputs remain below $2^w$.
We give details since even the generation of tables used quotient
and remainder. Put $b=K+4$, $S=2^b=16N$, and $F=2^{3w}$. Prepare
two tables for $0\le j\le S$,
\[
   L_j=\begin{cases}0&j=0,\\ \bits(j)&j>0,\end{cases}
      \qquad G_j=\floor{S^2/(S+j)}.
\]
Starting at $L_0=0,G_0=S$, increase the length by one if
$j+1\ge 2^{L_j}$. Decrease $G_j$ by one if $(S+j+1)G_j>S^2$.
The second update is exact because the real quotient decreases by
at most one between successive denominators. This needs no division.
Place the two tables at indices $S$ through $2S$ of banks $28,29$.
Keep $K$ from an initial execution of the length search in cell zero
of bank $10$, shifting all simulated bank-$10$ addresses by one.
The original cells have indices below $S$ before this shift. With
$3S$ cells per bank there is no overlap and all addresses fit.
Setup takes at most $3500N$ steps.

For $0<y<2^w$ find its bit length using $16$ limbs of $b$ bits
by shifts and subtraction. To keep the low $b$ bits of $z$ use
$z-(\floor{z/2^b}2^b)$, whose subtrahend is at most $z$. The maximum
over nonzero limbs of their table length plus their bit offset is the
answer, since $w\le16b$.
Write $a=w-\bits(y)$ and $d=y2^a$, so $2^{w-1}\le d<2^w$.
Set
\[
 \lambda=w-(b+1),\quad \mu=3w-(w-1+b),\quad
 t=\floor{d/2^\lambda},\quad q=G_{t-S+1},\quad r_0=q2^\mu .
\]
Here $S\le t<2S$, $F=S^2 2^{\lambda+\mu}$,
$(t+1)q\le S^2$ and $S^2\le tq+3S$, the last inequality following
from $S^2<(t+1)(q+1)$ and $q\le S$. Hence
\[
   0\le (F-dr_0)/F\le 3/S\le 2^{-(K+2)}.
\]
Refine four times by $r'=\floor{r(2F-dr)/F}$, with a right shift.
If the relative error $(F-dr)/F$ is in $[0,2^{-e-1}]$,
the new error lies between zero and $2^{-2e-2}+d/F$ by expansion
of the square and rounding down. For $2e\le w$ the latter bound
is at most $2^{-2e-1}$. Thus the four steps starting at $e=K+1$
give $e=w$.

For $0\le x<2^w$, use
\[
    q_0=\floor{x r_4/2^{3w-a}} .
\]
Before flooring, this underestimates $x/y$ by at most
$(x/y)2^{-w-1}<1$. Add one if $(q_0+1)y\le x$. This gives the
quotient, and subtraction of its product with $y$ gives the remainder.
All reciprocals are at most $F$ and all product operands are at
most $2F$, with $4F^2<2^{8w}$. The shift counts, even the offsets
in the fixed limb scan, are below $8w$.

Replace each occurrence by these fixed expressions. All original
operations on the smaller words preserve their value. An induction
on expressions proves the simulation for values, then an induction
on commands proves it for memory and time, using the same evaluated
loop bounds and branch outcomes. For an explicit multiplier, let $W_p$
sum the sizes of all expanded expressions at command sites in the
original code $p$, counting both branches once, each loop body once,
translated addresses, and an extra unit per store or skip. Each
executed command's expression charges increase by a factor of at
most $W_p+1$ even with duplicated subexpressions. The other charges
are unchanged. The initial $3500N$ steps and sequence overhead fit
by increasing the multiplier to $W_p+3$ on the budget including
ranking. Its fourth power is the promised constant for this translation.

\subsection{Removing multiplication}
Apply another translation to the entire division-free program,
including its table generation. Keep the word size $8w=128(K+1)$.
Now each bank has $64N$ cells. Reserve cell zero in bank $10$ as
before, shifting the previous image of this bank by one more cell.
Rerun the length search to fill the new cell. Put $l=K+1$,
$R=2^l=2N$. At indices $48N+i$ of bank $30$, for $0\le i\le4N$,
build the squares $C_i=i^2$. Start at zero and update by
$C_{i+1}=C_i+i+i+1$. The offset is $3$ shifted left by $K+4$.
All squares are at most $16N^2$, indices are below $64N$, and the
setup costs at most $350N$ steps, allowing $40N$ for length search
and $60$ per square in addition to loop control and initialization.

For digits $u,v<R$ the product is
$(C_{u+v}-C_u-C_v)/2$, using a single right shift for the division
by two. Both subtractions are exact. To multiply words $x,y$, first
define the product with a single digit by expanding $x$ from the low
end. If $x=x_0+Rx'$ with $x_0<R$, use
\[
    xv=x_0 v+R(x'v).
\]
Then expand $y=y_0+Ry'$ and use $xy=xy_0+R(xy')$. Unroll each
expansion to $128$ digits, returning zero at depth $128$. Each
quotient is a right shift and the low digit uses two shifts and a
subtraction. Scaling by $R$ uses one left shift. In either expansion
both summands and the unshifted recursive product are at most the
full product of that call. Induction therefore gives a legal exact
evaluation whenever the original product fits, even with a zero
operand and a maximal other operand.

The previous addresses were all below $48N$. They still address the
simulated data after translation, and no translated store reaches
the squares. The same execution induction applies. If $p'$ is the
division-free program and $W'_{p'}$ the expression weight for this
second translation, $W'_{p'}+2$ times the previous budget covers
both the execution and the new startup since that budget exceeds
$350N+1$. The constant in \eqref{eq:quartic} can thus be taken as
$((W_p+3)(W'_{p'}+2))^4$. This proves Theorem~\ref{thm:main}.
\hfill$\square$

\section{All inversion counts in one run}\label{sec:vector}
We prove Theorem~\ref{thm:vector}. The obstacle to returning the
entire sequence $I$ is the width of a partial answer. It can take
$K$ bits even when a record occupies $L$ bits. We store only a
residue. To recover the answer, an estimate with a large additive
error suffices. We will get such an estimate by updating just one
counter per point.

\subsection{The contribution of one strip}
Stable ranks preserve the truth of $A[j]>A[i]$ whenever $j<i$.
Append the same increasing suffix as in Section~\ref{sec:count}.
It changes no old answer and its new answers are zero.
For padded rank $x_i$ and integer $b>0$ write
\[
  D_i(b)=\sum_{j<i}[\floor{x_j/b}>\floor{x_i/b}].
\]
Initially all entries in bank nine are zero. We maintain
$I_i-D_i(b)$ there, starting with $b=1$.
For a strip of radix $d$ put
\[
 u_i=\floor{x_i/b},\qquad g_i=\floor{u_i/d},\qquad t_i=u_i\bmod d.
\]
The desired increment is
\begin{equation}\label{eq:piece}
 F_i=D_i(b)-D_i(bd)=\sum_{j<i}[g_j=g_i,\ t_j>t_i].
\end{equation}
The equality follows by splitting the comparison at the quotient.
The next base is $bd$. At $b=N$ every $D_i(b)$ is zero. A final
scan sums the entries into bank one.

For a binary strip, $F_i$ is zero for odd $u_i$, and for even $u_i$
it is the number of earlier occurrences of $u_i+1$. A frequency
array indexed by $u$ gives a linear-time scan. Clear indices through
$N$ so even the unused sibling read for an odd key is valid.
Use this version on all bits if $h<64$, and just the lowest $3h$
bits otherwise.

\subsection{Computing short residues}
In the large branch set
\[
  l_*=\floor{L/4},\qquad C=2^{3l_*}.
\]
Take strips of $l_*$ bits, shortening the last as before, so that
$d\le 2^{l_*}$, $dC\le2^L$ and $2d^2\le C$. We compute
$v_i=F_i\bmod C$. Group the $t_i$ by $g_i$ and pack as before.
Multiply each occupied word (including the final partial or zero
word) by $C$. Each original field is below $d$, so this puts the
digits above empty residue fields with no carry between records.
The product is below $2^W$. The algorithm visits exactly the
allocated word prefixes in each group.

When the remaining radix is $e$, the record for $i$ has value
\begin{equation}\label{eq:vec}
  (u_i\bmod e)C + \big((D_i(be)-D_i(bd))\bmod C\big)
\end{equation}
in the stream for $\floor{u_i/e}$, in order of $i$.
This holds for $e=d$. Consider splitting from $ek$ to $e$, where
$k\le s$ is the next digit radix. The next tag is the record divided
by $eC$ and rounded down. It equals $\floor{u_i/e}\bmod k$.
By~\eqref{eq:piece}, the increment in the low field is precisely
the number of earlier larger tags in this parent, reduced modulo $C$.

Prepare a scratch copy of the parent with these increments applied.
Start a word $P$ at zero, using $s$ fields of $L$ bits. Field $P_t$
is the number of tags above $t$ in the preceding batches, modulo
$C$. Assemble all $M$ current tags in a word $Z$ as in the scalar
program. For each input word of the batch, the bank-$22$ table takes
its row number $a_0$, the word itself, $Z$ and $P$. In the field for
$j\in[B]$ put $r=a_0B+j$, $t=Z_r$ and replace the old value $x$ by
\[
  \floor{x/C}C+
   \left(\left(x+P_t+\sum_{l<r}[Z_l>t]\right)\bmod C\right).
\]
After all rows the bank-$23$ table on $P,Z$ adds
$\sum_{l<M}[Z_l>t]$ to each $P_t$, reducing modulo $C$.
These formulas are bounded expressions of Section~\ref{sec:tables}.
The counter word occupies $sL\le W$ bits. All summands are small
enough that even $2\cdot 2^L+M<U$, and $C\mid 2^L$ ensures the
updated fields still fit. The expression language also defines
each unused entry safely.

Only residues have changed, so the scalar code can route the
scratch copy with divisor $eC$. This retains the remainder modulo
$eC$ in each child and proves~\eqref{eq:vec} by induction. For this
reuse the implementation resets the scalar accumulator per parent
and discards its scalar answer, which still satisfies the original
overflow bound. Bank one holds $P$ only during preparation.
Since $M\mid b$, every child fits the original full-batch layout.
At $e=1$ the stream for $u_i$ holds just the residues, in input order.
It starts at address $4bu_i$ of bank three. With
$c_u=\abs{\{j<i:u_j=u\}}$, the field for $i$ is at word offset
$\floor{c_{u_i}/B}$ and lane $c_{u_i}\bmod B$. Its ordinal is below
$b$, the exact size of that stream. The final scan computes these
ordinals as it goes. No inverse permutation or stored original
position is needed.

\subsection{A rotating estimate}
Along with the frequency array $c$, maintain an array $G$ of $N$
estimates. Clear both at the start of a strip. At position $i$
first read $v_i$ as above, then compute
\begin{equation}\label{eq:recover}
  A_i=G[u_i]+d^2,\qquad
  F_i=A_i-\big((A_i+C-v_i)\bmod C\big).
\end{equation}
Add $F_i$ to the appropriate output entry. Finally set
$r=c_{u_i}\bmod d$. If $r<t_i$, increase $G[g_i d+r]$ by $d$.
Then increment $c_{u_i}$. These updates cost constant time. In
particular there is no loop over the possible target digits.

To verify the estimate, fix group $g$ and target digit $r$.
A higher digit $t$ with $c$ occurrences so far has contributed
$d$ times the number of integers in $[c]$ congruent to $r$ modulo
$d$. Each full cycle of $d$ occurrences contributes $d$.
A partial cycle contributes zero or $d$, so the absolute difference
from $c$ is at most $d-1$. Summing over fewer than $d$ higher
digits gives
\[
     |G[u_i]-F_i|<d^2.
\]
Consequently $F_i\le A_i<F_i+C$. Since $v_i<C$, the inner
subtraction in~\eqref{eq:recover} is nonnegative, the remainder
equals $A_i-F_i$, and the outer subtraction is exact.
During this scan the estimates stay below $N+d^2$ and
$A_i+C\le N+2d^2+C\le3N$, since $C\le U\le N$. The only
estimate address updated is strictly below $u_i$.
The frequency and estimate arrays reuse banks two and four.
For binary strips the implementation also performs the rotating
updates, but the sibling count already gives the answer.

For a numerical example take $d=4$, $C=64$, $b=128$ and a query
digit of one. Suppose digits two and three of the same group have
appeared $73$ and $69$ times. The correct increment is $142$.
The stream yields $14$ after two wraps. The estimate is
$4(18+17)=140$, since neither partial cycle has reached slot one.
The upper endpoint is $156$, and subtracting
$(156+64-14)\bmod 64=14$ gives $142$.

\subsection{Cost of the vector program}
A sweep includes clearing counters, reading each rank with padding,
computing a contribution, and updating both arrays and the answer.
The recovery expression costs $38$ operations, including field
extraction. Allow $230$ per point and $300N$ per sweep with loop
overhead and clearing. The answer array is initialized separately.
The binary branch, including ranking, costs at most
$3200N+700KN\le3900KN$. Thus
\[
  T^4H \le (n+1)^4 K^2\,2^{2H+70}.
\]
For $H\le576$, $2H+70\le512J$, by splitting at $H=128$.
Also $2H+70\le 2^{21}J_*^2$ in this range.

For the large branch, $4l_*=L$ since $4\mid s$. There are
$R_1=\ceil{(K-3h)/l_*}\le4R_0$ strips. Each strip uses at most
$L/h$ digit levels. Per batch the preparatory copy costs at most
$240s$ for reading, tag collection, the row lookups and the
counter lookup. Including all parent overhead, the new level
budget is
\[
       T_{**}=(N/M)(3400s+800g)\le2T_*.
\]
In addition to the original regrouping, opening the residue fields
costs at most $100N$ per strip, since each group takes at most $80$
times its length plus constant loop costs. Including the recovery
scan, the total satisfies
\begin{align*}
 T &\le 3200N+1800N+100N+960hN\\
   &\quad+R_1\big(620N+(L/h)(T_{**}+60)+40\big)
      \le 2^{32}NBE .
\end{align*}
Here the setup includes building two more tables. We used $h\le B$
and the previous bounds on $R_0$ and $R_0(L/h)(T_*+60)$.
It follows that $T^4H\le(n+1)^4K^2\,2^{144}E^4$, which
implies~\eqref{eq:quartic} since $J\ge2$ and $J_*\ge1$ on this branch.
All scratch arrays and the extra tables fit in the same bank
capacities. Neither arithmetic translation shifts the two output
banks. Applying both translations proves the restricted variant and
completes the proof of Theorem~\ref{thm:vector}.
\hfill$\square$

\subsection{Offline dominance and rectangle counts}
\begin{corollary}\label{cor:offline}
Given a list of red points and a list of closed axis-aligned
rectangles, count the red points in each rectangle, with
multiplicity. Let $n$ be the combined length and each coordinate
an unsigned $16(K+1)$-bit word. A fixed program on $128(K+1)$-bit
words using addition, truncated subtraction, comparison, shifts and
memory achieves~\eqref{eq:quartic} up to a constant multiplier on the
right with $32$ banks of $256(n+1)$ words each. This includes weak
dominance queries by taking the lower corner to be the origin.
\end{corollary}

\begin{proof}
Write a rectangle as $[a,b]\times[c,d]$, with $a\le b$ and $c\le d$.
We first describe one corner calculation. Regard the corner of each
query as a blue point. Each coordinate imposes either a weak upper
test ($x\le b$) or a strict lower-endpoint test ($x<a$), and
similarly for $y$. Number the $r$ red points first, followed by the
blue points in query order. Assign distinct increasing ranks
$X_i,Y_i\in[n]$ separately in the two coordinates. For a weak
test use stable ranks in the given order. For a strict test
reverse the input before ranking and undo the reversal on the
array of ranks. Thus for a red $i$ and a blue $j$,
$X_i<X_j$ is precisely the first test, including its tie rule.
The analogous assertion holds for $Y$.

Scatter $n-Y_i$ to position $X_i$ and run the vector program
of Theorem~\ref{thm:vector}. Gather its entries at positions
$X_j$. Repeat with every red key replaced by zero and all blue
keys unchanged. At a blue $j$, the second answer counts just the
earlier blue positions with larger key, since blue keys are positive.
Subtracting it from the first gives the number of red $i$ passing
both tests. Both calls use length $n$, even for an empty color class.

Let $U$ denote a weak upper test and $L$ a strict lower-endpoint
test. With the two letters denoting the choices for $x$ and $y$,
return $UU+LL-LU-UL$. For each red point this is the expansion of
\[
   ([x\le b]-[x<a])([y\le d]-[y<c]).
\]
The sum of the two positive counts is at most $2r$ and at least
the sum of the negative counts. Neither subtraction truncates.
No endpoint arithmetic is required.

\paragraph{Storage and charges.}
The register holding $n$ is unchanged. At offset $D=128(n+1)$,
banks zero through three hold the $a,b,c,d$ columns, each
prefixed by the corresponding red coordinate array. For instance
$x$ occurs at the start of both the $a$ and the $b$ column.
Bank four holds $r$ at $D$. This input layout takes a linear copy
from ordinary coordinate pairs. The fixed program starts with the
four columns. It saves $X,Y$ in banks six and seven, the first
gathered vector in bank eight, and the four corner results in
banks ten through thirteen, each starting at $D$. Bank five
receives the final answers from cell zero in query order.
All saved indices are below $2D$ and $32\cdot 2D\le 2^{128(K+1)}$.

Each of the sixteen jobs uses the first $64N\le D$ cells per bank.
Clear the first $D$ cells of all banks before each job, then
populate bank zero. A job cannot change saved data. Indeed an
execution with a smaller bank capacity extends to the larger one
while preserving all higher cells, by induction on expressions and
commands. Clearing costs at most $32001(n+1)$, populating at most
$110(n+1)$, and saving at most $120(n+1)$, by counting the fixed
loops and their address expressions. Let $T_0$ be the budget of the
ordinary word-key vector algorithm, including its $3200N$ ranking
allowance. It also covers a ranking job alone. For either source
program $p$, put
\[
  F_p=(W_p+3)(W'_{p'}+2)+34000
\]
with the two weights of Section~\ref{sec:time}. Each job including
its surrounding scans costs at most $F_p T_0$, since $T_0\ge n+1$.
The final scan costs at most $120T_0$. There are eight ranking
jobs and eight vector jobs. With sixteen sequence charges the
multiplier in~\eqref{eq:quartic} can be taken to be
$(8F_{\rm rank}+8F_{\rm vector}+136)^4$.
\end{proof}

\section{Formalization and limitations}\label{sec:formal}
The Lean~4 development uses finite code and a checked execution
relation \lean{Inv.RAM.Run}. Each successful expression evaluation
requires word-sized operands and result, a legal operation and,
for a read, an in-range index. Stores and loops have their own
address and iteration rules. A weakening rule permits an upper
budget. By induction on derivations, \lean{Inv.RAM.Run.sound}
identifies the resulting memory with the deterministic interpreter
and bounds its charge. Intermediate memories in the loop rule are
witnesses to executing each iteration in sequence. No arbitrary
memory transition has a rule. The pair specification is a double
sum of indicators over index ranges.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
First circuit & \lean{Fast.Scale.closed}\\
Commutator polynomial & \lean{Fast.Cascade.bounded_conjugation}\\
Block selection & \lean{Fast.Cascade.Flexible.select}\\
Selected conjugations & \lean{Fast.Cascade.marked_cost}\\
Smaller weighted sums & \lean{Fast.Cascade.supply}\\
Stronger circuit & \lean{Fast.Cascade.closed}\\
Permutations & \lean{Inv.RAM.exact_inversion_bound}\\
Interpreter corollary & \lean{Inv.RAM.exact_inversion_execute}\\
Word keys with ties & \lean{Inv.RAM.exact_word_inversion_bound}\\
Without division & \lean{Inv.RAM.division_free_inversion_bound}\\
Add and shift & \lean{Inv.RAM.multiplication_free_inversion_bound}\\
Inversion sequence & \lean{Inv.RAM.exact_word_inversion_vector}\\
Restricted sequence & \lean{Inv.RAM.multiplication_free_inversion_vector}\\
Rectangle counts & \lean{Inv.RAM.offline_rectangle_bound}\\
Asymptotic comparison & \lean{Inv.RAM.every_fixed_loss}\\
\bottomrule
\end{tabular}
\caption{Entry points. The main RAM results are in \lean{Fast/Main.lean}.}
\end{table}

Eight RAM theorems have independent statements in
\lean{Challenge.lean}. The scalar programs are
\lean{Fast.Tab.program} and \lean{Fast.Tab.onWords}.
The vector program is \lean{Fast.Vec.onWords}. Both word-key programs
can be translated by \lean{Fast.Arith.compile} followed by
\lean{Fast.Shift.compile}. The individual specification
\lean{Inv.inversionsEndingAt} sums indicators over the prefix before
a given index. For Corollary~\ref{cor:offline},
\lean{Fast.Geo.program} computes the length of the list filtered by
the four inclusive inequalities, separately for each rectangle.

For every integer $Q\ge1$ and $D\ge0$, beyond a threshold
depending only on these parameters and the final program, we have
\[
    D T^{4Q} H^Q \le (n+1)^{4Q} K^{2Q} H .
\]
Indeed $D(c\,2^{512J})^Q\le H$ eventually for every fixed
multiplier $c$. Taking $1/(4Q)\le\eta$ gives the little-$o$
comparison in the introduction. No such threshold is needed as input.
The historical comparison, interpretation of asymptotic notation and
experimental checks are separate from the formal integer claims.

The bound is intended for asymptotic analysis. Both the activation
threshold and the cost of exhaustive circuit search rule out a
practical implementation of the fast branch at ordinary sizes.
Tests of the exported program on small permutations exercise the
binary branch. Separate small-parameter tests of the packed counting
code use elementary Walsh circuits and evaluate tables on demand.
They do not execute the full search at its intended parameters.
The expanded arithmetic expressions are also tested separately, with
equal subtrees shared for value checks. The cost proof charges the full
expansion. Even the replacement for a product of two registers has
over $43$ million expression nodes.

\paragraph{Limits of the method.}
The factor $\loss$ remains. Each reduction of a weighted sum
uses a constant number of smaller weighted sums. Those constants
multiply over the reductions within a transform. A polynomial
in the logarithm of the width remains, and this factor recurs as the
transform width shrinks. This leaves open the exact square-root
rate for Walsh circuits. The depth and size results of
Ye \cite[Appendix A]{ye} also give fixed-loss bounds near that
regime. For inversions, even a constant transposition rate in a
strip method has a limitation. With strips of width $l$, digit
width $h$ and rate $F$, the two terms to balance are of order
$nK/l$ for grouping and $nlF/h$ for the packed levels. A choice
$h=O(H)$ and $F=1$ still gives a minimum of order
$n\sqrt{K/H}$ for this expression. This observation concerns
that accounting only. It gives no general lower bound.
In particular, the construction does not achieve
$O(n\log^{0.49}n)$ or $O(n\log\log n)$.

\paragraph{Related formalizations.}
The \href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/lean/docs/130.md}
{Lean development} for~\cite{fourier} includes the circuit bounds
for general finite abelian groups with a fixed positive exponent
loss in the upper bound. Sussman's
\href{https://github.com/jacobalansussman/wht-power-saving-lean/tree/0788bc656827ff2e7e44f5a77299eea19f0002fe}
{exact-arithmetic Fourier development} addresses a different RAM
model. The \href{https://github.com/rtyu-1/coded-sorting-lean/tree/b6028c386af83ed545ddbb65a8814db846f87112}
{formalization of coded sorting} by Li, Li and Liu counts
external-memory transfers. We use independent Lean proofs and charge
all word operations in the inversion program.

\end{document}